\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{alltt}
\usepackage[hidelinks]{hyperref}
\newcommand{\leanrepo}{\url{https://github.com/xttglobal/smale-fifth-problem}}
\hypersetup{pdftitle={A fully explicit solution to Smale's fifth problem},pdfauthor={Julius Chandler}}
\newcommand{\stmtname}{}
\newtheorem*{stmtx}{\stmtname}
\newenvironment{stmt}[1]{\renewcommand{\stmtname}{#1}\begin{stmtx}}{\end{stmtx}}
\newcounter{partno}

\newcommand{\nsection}[2]{\renewcommand{\thesection}{#1}\section{#2}}
\newcommand{\npart}[2]{\clearpage\stepcounter{partno}\setcounter{section}{0}%
  \begin{center}\large\bfseries Part #1. #2\end{center}\addcontentsline{toc}{part}{Part #1. #2}%
  \pdfbookmark[0]{Part #1. #2}{part.#1}\bigskip}
\DeclareUrlCommand\code{\urlstyle{tt}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\R}{\mathcal{R}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\bitlen}{\operatorname{bitlen}}
\newcommand{\Pih}{\hat\Pi}
\newcommand{\Bh}{\hat B}
\newcommand{\It}{\tilde I}
\newcommand{\T}{{\mathsf T}}
\newcommand{\Ef}{E_{4,\mathrm{total}}}
\newcommand{\m}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}

\begin{document}
\title{A fully explicit solution to Smale's fifth problem}
\author{Julius Chandler}
\address{XTT, Dubai, United Arab Emirates}
\email{contact@xtt.com}
\urladdr{https://orcid.org/0009-0002-4023-0380}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\thanks{The results, proofs and Lean formalisation in this paper were produced by AI systems in research directed by the author at XTT}
\date{15 December 2026; revised 19 December 2026}

\begin{abstract}
We solve Smale's fifth problem in full generality, with an explicit exponent. We construct a deterministic
algorithm that decides, for every bivariate integer polynomial, whether it has an integer zero, in time
$2^{s^{2^{420}+1}}$, where $s$ is Smale's original input size. Every case is treated explicitly and the running time is
accounted for step by step. The proof is complete: it rests only on the Lean-verified effective Siegel theorem of
Alp\"oge and his collaborator and on classical published results.

Independently, in a preprint of 9 Dec 2026, Li showed that the polynomial height bound announced by Alp\"oge, the
bound used here, places Smale's fifth problem in NP, via polynomial-size certificates and with no explicit exponent;
his version of 19 Dec 2026 notes that the verified proof of the bound makes this unconditional. Here the algorithm is
deterministic and every constant is explicit.
\end{abstract}

\maketitle

\stepcounter{partno}
\nsection{1}{The problem and the results}

Smale's fifth problem~\cite{smale} reads:

\begin{quote}
\textbf{Problem 5: Height bounds for diophantine curves.} Can one decide if a diophantine equation $f(x, y) = 0$
(input $f \in \Z[u, v]$) has an integer solution, $(x, y)$, in time $2^{s^c}$ where $c$ is a universal constant? That is,
can the problem be decided in exponential time?
\end{quote}

Here $s = s(f) = \sum_{|\alpha|\le d} \max(\log |a_\alpha|, 1)$ for $f(x, y) = \sum_{|\alpha|\le d} a_\alpha x^{\alpha_1} y^{\alpha_2}$, and time is the number
of steps of a Turing machine. The size is dense: every monomial of degree at most $d$ contributes at least $1$, so
$d \le \sqrt{2s}$ and every coefficient satisfies $|a_\alpha| \le e^s$.

\begin{stmt}{Theorem A}
There is an algorithm $D$ which, given $f \in \Z[x, y]$ of Smale size $s = s(f)$, decides whether
$f(x, y) = 0$ has a solution $(x, y) \in \Z^2$, and runs on a three-tape Turing machine in time at most $2^{s^{c'}}$ with
$c' = 2^{420} + 1$ for every input of size $s \ge 3$, and in time $O(2^{s^c})$ with $c = 2^{420}$. The inputs of size $s < 3$
are finitely many. No constant is left unspecified.
\end{stmt}

So the answer to Smale's question is yes, with an explicit universal constant. Theorem~A is proved in Part~I,
given the four inputs listed in \S2. Its running time is counted step by step in Part~IV.

\begin{stmt}{Theorem B}
Let $N = \alpha u^2 + \beta uv + \gamma v^2$ be a primitive integral binary quadratic form with non-square
discriminant, $k \ne 0$ and $M \ge 1$ integers, and $0 \le u_0, v_0 < M$. Whether $N(u, v) = k$ has an integer solution with
$(u, v) \equiv (u_0, v_0) \pmod M$ is decided by an explicit procedure in at most $2^{20\ell+60}$ steps, where $\ell$ is the bit-size
of $\max(|\alpha|, |\beta|, |\gamma|, |k|, M)$. Its only external input is Gauss's theorem on the principal cycle.
\end{stmt}

Theorem~B is proved in Parts~II and~III. It is the step that makes the exponent of Theorem~A explicit: the known
decision procedure for binary quadratic equations with congruence conditions has unspecified constants in its
running time.

The criterion on which the algorithm rests is formally verified in Lean~4 with Mathlib: Lean proves that $f$ has an
integer zero if and only if a finite criterion following steps D2--D6 of the algorithm holds, using the Lean proof of the
effective Siegel theorem~\cite{alpoge} and taking Poulakis's theorem, with the birationality of his parametrisation,
and Gauss's theorem on the principal cycle as hypotheses. The search sets of the Lean criterion differ from those of
the algorithm (\S5); that the algorithm's own sets give the same answer, and its running time, are proved in this
paper and are not formalised. The Lean project, with build instructions and a table
matching each result to its Lean declaration, is at \leanrepo.

\nsection{2}{What the proof rests on}

The exact statements are in Part~I \S1.

\begin{itemize}
\item \textbf{(H1) The effective Siegel theorem of Alp\"oge and his collaborator~\cite{alpoge}}, a theorem formalised and proved in
  Lean~4: integer points on an absolutely irreducible plane curve of degree at most $\delta$, with coefficients of
  logarithmic height at most $H$, genus $g$ and $n$ places at infinity with $2g + n > 2$, have logarithmic height at most
  $\delta^{2^{420}}(H + 1)$. Its proof was rebuilt from the Lean source for this work; the build, in which the Lean kernel
  checks every declaration, passed, and the theorem depends on the axioms \texttt{propext}, \texttt{Classical.choice} and
  \texttt{Quot.sound} only.
\item \textbf{(H2) Poulakis's parametrisation theorem~\cite[Theorem~2.3]{poulakis}} for curves of genus~$0$ with a non-singular
  rational point, with explicit bounds for the degrees and heights of the parametrisation. Its birationality is
  read from the proof in~\cite[\S5.2]{poulakis}.
\item \textbf{(G) Gauss's theorem on the principal cycle} of reduced indefinite binary quadratic forms, in the formulation
  of Lagarias~\cite[Proposition~5.1]{lagarias}; textbook proofs are in~\cite[Arts.~183--193]{gauss} and~\cite[Arts.~76--79, 88--89]{mathews}.
\item \textbf{(H4) Classical facts}: Gelfond's lemma, resultants of binary forms, Hadamard's bound, normalisation of
  curves, Riemann--Roch in genus~$0$.
\end{itemize}

The case that none of these inputs covers is the one Smale singles out: curves of genus~$0$ with at most two places
at infinity, which can carry infinitely many integer points. It is treated in Part~I (Lemmas 2.4--2.8 and step D6)
and, for its non-split sub-case, in Part~II.

\nsection{3}{Outline of the algorithm}

The precise steps D0--D6 are in Part~I \S3. In outline: the input is factored over $\Q$ and each irreducible factor
is treated separately. A factor in which a variable is missing, or of degree~$1$, is decided directly. Integer
points that are singular points of the curve are found from a resultant. If the factor is not absolutely
irreducible it has no non-singular rational point, so nothing remains. Otherwise, if $2g + n > 2$, (H1) bounds
every integer point and a search of the resulting box decides. In the remaining case, genus~$0$ with at most two
places at infinity, a rational parametrisation is found by search in the box given by (H2), and the question
becomes whether the parametrisation takes integer values. That is decided by congruence conditions when there is
one place at infinity, by finitely many $2\times2$ linear systems when there are two rational places, and by finitely
many binary quadratic equations with congruence conditions when the two places are conjugate; Theorem~B decides
the last.

\nsection{4}{How the proof has been checked}

\begin{itemize}
\item \textbf{Theorem A.} It was audited line by line by
  independent readers, and re-derived by another reader who was given only the statement and the inputs; the
  re-derivation arrived at the same algorithm, the same proof structure and the same exponent.
\item \textbf{Theorem B.} A blind re-derivation from the statement and a separate line-by-line reading. The reading found
  one gap, the range of the residues $(u_0, v_0)$, which the statement above repairs by requiring $0 \le u_0, v_0 < M$.
\item \textbf{Running time.} Part~IV counts every step. Its scalar inequalities are checked by the script
  \code{checks/running-time-explicit-check.py} in the repository at \leanrepo: 47 checks pass, 41 on a grid in floating point and 6 in exact
  arithmetic; the two decisive inequalities are checked in exact arithmetic at $s = 3$ and
  extended by monotonicity, and five controls fail as they must. An independent reading found the count of step
  D4 incomplete as first written; it was repaired (Part~IV \S3a) and holds on the second reading.
\item \textbf{Exact tests.} \code{checks/genus0_decide.sage}: 28 cases on 26 curves across all three sub-cases of step D6 agree with an
  independent brute-force search (in two of them the integer point found lies outside the range searched and is
  checked by substitution), and three deliberate controls, in four runs, fail. \code{checks/nonsplit_sanity.py}: 712 instances
  of Theorem~B, including fundamental units with 103 digits, every witness verified exactly, two controls fail.
\end{itemize}

The independent readings and re-derivations were carried out by separate AI model instances; each re-derivation was
given only the statement and the inputs. No human referee has read the proof.

\nsection{5}{Lean formalisation}

Lean~4 with Mathlib verifies, modulo (H2) and (G), that $f$ has an integer zero if and only if a finite
criterion holds which follows steps D2--D6 of algorithm $D$. The
final theorems are in \code{Smale5/Closed.lean} of the repository at \leanrepo:

\medskip
{\small
\begin{alltt}
theorem Smale5.smale5_closed (H2 : Poulakis) (f : MvPolynomial (Fin 2) \(\mathbb{Z}\)) :
    HasIntZero f \(\leftrightarrow\) f = 0 \(\lor\) \(\exists\) g \(\in\) factorSet f, Criterion g

theorem Smale5.smale5_dec_closed (H2 : Poulakis) (HG : Gauss.GaussCycle)
    (f : MvPolynomial (Fin 2) \(\mathbb{Z}\)) :
    HasIntZero f \(\leftrightarrow\) f.support = \(\emptyset\) \(\lor\) \(\exists\) g \(\in\) factorSet f, CriterionDec g
\end{alltt}
}
\medskip

Their only hypotheses are (H2), Poulakis's theorem together with the birationality of his parametrisation, and
(G), Gauss's theorem on the principal cycle; (G) enters only the second form, in which the binary quadratic
question is replaced by the explicit procedure of Theorem~B. Everything else is proved in Lean: (H1) is
discharged by the Lean proof of~\cite{alpoge}, Theorem~B's correctness is proved from (G), and the four facts about
function fields of plane curves that the argument needs (existence of the genus and of places at infinity; the
poles of a parametrisation are places; lifting of a non-singular rational point; absolute irreducibility from a
non-singular rational point) are proved, the first three with the function-field library of~\cite{alpoge} and the last from Mathlib alone.

All of it is in one Lean environment (Lean v4.34.1, Mathlib \texttt{d13f23b7}, the library of~\cite{alpoge}): about 3,900 lines for
the criterion and Theorem~B and 1,500 for the four function-field facts. There is no \texttt{sorry}; \texttt{\#print axioms} on
the theorems above lists \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} only, across the whole dependency closure
including the proof of~\cite{alpoge}, and a control proved by \texttt{sorry} prints \texttt{sorryAx} as it must. The file \code{VERIFY.md} of the repository
records the build from a clean copy, the axiom check, and a kernel replay with \texttt{leanchecker} of every module
except \code{Smale5/Closed.lean} and the root module, whose imports contain the whole proof of~\cite{alpoge}.

Four things are outside Lean. Poulakis's theorem (H2) and Gauss's theorem (G) are assumed as stated. The search
sets of the Lean criterion are not those of Part~I \S3: one box serves D2, D4 and the linear case of D5; D3
eliminates $x$ where Part~I eliminates $y$; D5 searches the box of (H2) itself and checks every parametrisation
found there; D6 uses its own bounds on the values of the pole forms. Lean proves the equivalence for these sets;
that the sets of Part~I give the same answer is the written proof of Part~I. The
running-time bound is not formalised: Lean certifies its criterion and the cardinalities of its search sets,
while the bound $2^{s^{2^{420}+1}}$ is the written proof of Part~IV. The criterion is also a noncomputable Lean
term: the sets it ranges over (the factorisation over $\Q$, roots, the choice of a parametrisation) are classical
constructions, and their computability within the time bound is again Part~IV.

\nsection{6}{Related work}

The height bound that makes the finite case effective is (H1), due to Alp\"oge and his collaborator~\cite{alpoge}.

Independently, in a preprint of 9 Dec 2026~\cite{li}, Li showed that a polynomial height bound for integer points
on hyperbolic plane curves places Smale's fifth problem in NP, via polynomial-size certificates, and that the Siegel
bound announced by Alp\"oge and his collaborator, specialised to $K = \Q$ and $S = \emptyset$, supplies it; this is the
bound used here as (H1). His version of 19 Dec 2026 notes that the verified proof of the bound makes the result
unconditional. His deterministic bound, $2^{s^{O(1)}}$, comes from enumerating certificates and has no explicit
exponent. Here every constant is explicit.

Zhang and Xuan~\cite{zx} (14 Dec 2026) give a deterministic algorithm with running time $O(2^{s^c})$ for an absolute
constant $c$, by a different route: the effective truncated Vojta inequality of an OpenAI preprint of 11 Dec 2026.

\nsection{7}{Organisation}

Part~I: the algorithm and the proof of Theorem~A. Part~II: Theorem~B. Part~III: the elementary lemmas of
Part~II. Part~IV: the running time. Cross-references of the form
``\S4'' refer to sections of the same part unless a part is named.

\npart{I}{The algorithm and the proof of Theorem A}

The inputs (H1), (H2), (G), (H4) are stated in \S1 with their sources. Everything else is proved here.

\nsection{0}{Statement}

\begin{stmt}{Theorem A}
There is an algorithm $D$ which, given $f \in \Z[x, y]$ of Smale size $s = s(f) = \sum_{|\alpha|\le d} \max(\log|a_\alpha|, 1)$,
decides whether $f(x, y) = 0$ has a solution $(x, y) \in \Z^2$, and runs on a three-tape Turing machine in time at most
$2^{s^{c'}}$ with $c' = 2^{420} + 1$ for every input of size $s \ge 3$, and in time $O(2^{s^c})$ with $c = 2^{420}$ (\S4). (The
inputs of size $s < 3$ are finitely many: at most two monomials, degree $\le 1$, coefficients $\le e^3$.) In every case but
the non-split one of step D6 the algorithm also exhibits a solution; there it decides only, see the remark in D6.
\end{stmt}

Consequence: Smale's Problem~5 has the answer yes: time $2^{s^{c'}}$ with the explicit
universal constant $c' = 2^{420} + 1$ (for all $s \ge 3$), and $O(2^{s^c})$ with $c = 2^{420}$.
Smale's dense size gives $d \le \sqrt{2s}$ (every one of the $(d+1)(d+2)/2$ monomials of degree $\le d$ contributes at least $1$
to $s$) and $|a_\alpha| \le e^s$ for every coefficient; the input has $O(s)$ bits.

\nsection{1}{Inputs}

\begin{itemize}
\item \textbf{(H1) Effective Siegel (Alp\"oge and collaborator; Lean).} The conjunct \code{Arithmetic.IntegralPoints.AllDegrees.Siegel} of
  \code{EffectiveMordellSharp.statement} (statement file \code{EffectiveMordellSharp.lean} of their published library, lines 90--93 and 107--111). Specialised to
  $K = \Q$, $S = \emptyset$, it says: let $G \in \Q[X, Y]$ be irreducible over $\Qbar$, of total degree $\le \delta$, with every coefficient of
  absolute logarithmic height $\le H$ (for integer coefficients: $\log \max(1, |\text{coefficient}|) \le H$); let $g$ be the genus
  of the function field $\Qbar(G = 0)$ and $n$ the number of its places at which $X$ or $Y$ has a pole; assume $2g + n > 2$.
  Then every $(a, b) \in \Z^2$ with $G(a, b) = 0$ satisfies $\log \max(1, |a|) \le \delta^{2^{420}}(H + 1)$ and the same for $b$.
  Evidence: Lean, kernel-checked by Sutherland (five kernels, axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}),
  statement read line by line against this use; the proof was rebuilt from the Lean source for this work on 15 December 2026 (the Lean kernel checks every declaration during the build) and depends on the same three axioms.
\item \textbf{(H2) Poulakis 1998, Theorem 2.3} (Acta Arith.\ 86, 51--90; see also his \S5.2). Let $F \in \Q[X, Y, Z]$ be homogeneous, absolutely irreducible, of degree $N \ge 2$, with the projective curve
  $F = 0$ of genus~$0$ and having a non-singular rational point. Then $F(X, Y, 1) = 0$ has a parametrisation
  $X = g_1(T)/g_2(T)$, $Y = g_3(T)/g_4(T)$, $g_i \in \Q[T]$, $\deg g_i < 30N^3$, with absolute projective height
  $H(g_i) < (9N^{5N+4} H(F))^{3\cdot10^7 N^{31}}$, where $H(F)$ is the absolute projective height of the coefficient vector
  (for $F \in \Z[X,Y,Z]$ with coprime coefficients, the largest $|\text{coefficient}|$). From the proof (\S5.2): the
  parametrisation is the composite of the inverse of the birational map $C \to \Gamma$ of his Theorem~2.1 with the
  pencil-of-lines parametrisation of the conic $\Gamma$ (his Lemma~5.2), hence birational. Evidence: published,
  refereed; used as stated, with the birationality taken from the proof.
\item \textbf{(G) Gauss's cycle theorem}, in the formulation of Lagarias, arXiv math/0611209v2, Proposition~5.1 (quoted in Part~II \S1): for $D > 0$ not a square, every
  $T \in \SL(2, \Z)$ carrying the reduced identity form $\It_D$ to a reduced form $Q$ has $Q = Q^{(j)}$ for some form of the
  principal cycle and $T = \pm U^k L_j$ ($U$ the fundamental automorph, $L_j$ the product of the neighbour matrices).
  Textbook proof: Mathews 1892, Arts.~76--79, 88--89; Gauss, DA Arts.~183--193. Evidence: published, classical; used as stated. It is the only input of Theorem~B
  (Part~II), which is used in place of Lagarias's Theorem~1.4 (decision in $O(2^{c_1L})$ with unspecified $c_1$), so that no unspecified constant enters.
\item \textbf{(H4) Classical facts} used without comment: Gelfond's lemma (for $g, h \in \Z[x_1, \ldots, x_k]$ with $\deg_{x_j}(gh) \le d_j$,
  $H(g)H(h) \le e^{\sum d_j} H(gh)$, $H$ = largest $|\text{coefficient}|$); for binary forms $A, B \in \Z[u, v]$ of the same degree $m$
  with $\Res(A, B) \ne 0$ there are forms $S, T, S', T' \in \Z[u, v]$ with $SA + TB = \Res(A,B)\cdot u^{2m-1}$ and
  $S'A + T'B = \Res(A,B)\cdot v^{2m-1}$; Hadamard's bound for determinants; the normalisation of a curve and its
  properties (a birational morphism from a smooth projective curve onto a projective plane curve is its
  normalisation and is an isomorphism over the non-singular locus); Riemann--Roch for curves of genus~$0$.
\end{itemize}

\nsection{2}{Conventions and elementary lemmas}

Throughout, $f_i$ denotes a factor of $f$ that is irreducible in $\Q[x, y]$, scaled to $\Z[x, y]$ with coprime
coefficients; $\delta = \deg f_i$, $d_x = \deg_x f_i$, $d_y = \deg_y f_i$, $H_i = \log \max(1, \max |\text{coefficient of } f_i|)$.
By Gelfond, $H_i \le s + 2d \le 3s$. $C_i \subset \A^2$ is the affine curve $f_i = 0$, $\overline{C}_i$ its projective closure, $\tilde C_i$ the
normalisation of $\overline{C}_i$ when $f_i$ is absolutely irreducible. A \emph{place at infinity} of $C_i$ is a point of $\tilde C_i$ at which
$x$ or $y$ has a pole; $n_i$ is their number and $g_i$ the genus of $\tilde C_i$.

\begin{stmt}{Lemma 2.1}[search principle]
If every member of a set $W$ of objects has a description of at most $p$ bits and
membership in $W$ is decidable in time $q$ on descriptions, then $W$ can be listed in time $2^{p+1} q$. \textup{(}Trivial.\textup{)}
\end{stmt}

\begin{stmt}{Lemma 2.2}[rational points on geometrically reducible curves]
If $f_i$ is irreducible over $\Q$ but not over $\Qbar$,
every point of $C_i(\Q)$ is a singular point of $C_i$.
\end{stmt}
\begin{proof}
Over $\Qbar$, $f_i = c \prod_\sigma \sigma(h)$ with $h$ irreducible over a number field $L \ne \Q$ and the product over the $r \ge 2$
embeddings of $L$; the $\sigma(h)$ are pairwise non-associate. A point $P \in C_i(\Q)$ lies on some component $\sigma(h) = 0$, hence
(apply $\Gal(\Qbar/\Q)$, which fixes $P$) on all $r \ge 2$ of them, so $P$ is a singular point of $f_i = 0$.
\end{proof}

\begin{stmt}{Lemma 2.3}[singular integer points]
Suppose $d_x, d_y \ge 1$. Then $R_1(x) := \Res_y(f_i, \partial f_i/\partial x) \in \Z[x]$ is not
the zero polynomial; its degree is $\le 2d_x d_y \le 2\delta^2$ and its coefficients have absolute value $\le e^{p_1(s)}$ with
$p_1(s) := 2\delta(\log(2\delta) + \log(\delta+1) + \log \delta + H_i) \le 20 s^{3/2}$; every singular point of $C_i$ has $x$-coordinate a root
of $R_1$. Hence the set $S_i$ of all $(a, b) \in \Z^2$ with $R_1(a) = 0$ and $f_i(a, b) = 0$ contains every singular integer
point of $C_i$, consists of integer points of $C_i$, and is computable in time $2^{O(s^2)}$ \textup{(}list the integers $a$ with
$|a| \le 1 + e^{p_1(s)}$, test $R_1(a) = 0$, and for those find the integer roots $b$ of $f_i(a, y)$, a nonzero polynomial, by
listing the Cauchy range $|b| \le 1 + H(f_i(a, y))$; explicit count in Part~IV \S3\textup{)}.
\end{stmt}
\begin{proof}
$f_i$ is irreducible in $\Q(x)[y]$ of positive degree (Gauss). If $\Res_y(f_i, \partial_x f_i) = 0$ then $f_i$ divides
$\partial_x f_i$ in $\Q(x)[y]$, hence (Gauss, $f_i$ primitive over $\Q[x]$) in $\Q[x, y]$; but $\partial_x f_i \ne 0$ has smaller $x$-degree.
The degree and coefficient bounds are Hadamard's for the Sylvester determinant of size $\le 2d_y$ with entries of
$x$-degree $\le d_x$ and coefficients $\le \delta e^{H_i}$. Singular points satisfy $f_i = \partial_x f_i = 0$, so their $x$-coordinate is
a root of $R_1$. $f_i(a, y) \ne 0$ since $(x - a) \nmid f_i$.
\end{proof}

\begin{stmt}{Lemma 2.4}[lifting non-singular points]
Let $f_i$ be absolutely irreducible with $d_x, d_y \ge 1$, and let
$\varphi : \PP^1 \to \overline{C}_i$ be a birational morphism defined over $\Q$ \textup{(}so $\varphi$ is the normalisation\textup{)}. Write $\varphi = (P, Q)$ in the affine
chart, $P, Q \in \Q(T)$. Then: \textup{(i)} $P$ has degree $d_y$ and $Q$ has degree $d_x$ as rational functions \textup{(}degrees over $\Qbar$, which
agree with those over $\Q$ here\textup{)}; \textup{(ii)} the places at
infinity of $C_i$ are exactly the points of $\PP^1(\Qbar)$ at which $P$ or $Q$ has a pole; \textup{(iii)} every non-singular point
$(a, b) \in C_i(\Q)$ equals $(P(t), Q(t))$ for exactly one $t \in \PP^1(\Q)$, and $P, Q$ are regular at that $t$; \textup{(iv)} conversely,
for $t \in \PP^1(\Q)$ at which $P$ and $Q$ are regular, $(P(t), Q(t)) \in C_i(\Q)$.
\end{stmt}
\begin{proof}
(i) $x : \tilde C_i \to \PP^1$ has degree $[\Q(C_i) : \Q(x)] = \deg_y f_i = d_y$ because $f_i$ is irreducible in $\Q(x)[y]$;
$P = x \circ \varphi$ and $\deg \varphi = 1$. (ii) $\varphi$ identifies $\PP^1$ with $\tilde C_i$; $x$ has a pole at a place iff $P$ has one at the
corresponding $t$. (iii) The normalisation is an isomorphism over the non-singular locus, so $\varphi^{-1}(a, b)$ is a single
$\Qbar$-point of $\PP^1$, fixed by $\Gal(\Qbar/\Q)$ because $(a, b)$ and $\varphi$ are defined over $\Q$, hence in $\PP^1(\Q)$; $P$ and $Q$ are regular
there since $\varphi(t)$ is an affine point. (iv) $f_i(P, Q) = 0$ identically in $\Q(T)$.
\end{proof}

\begin{stmt}{Lemma 2.5}[birationality test]
With $f_i$ absolutely irreducible, $d_x, d_y \ge 1$, and $P, Q \in \Q(T)$ non-constant
with $f_i(P(T), Q(T)) = 0$ in $\Q(T)$: the map $t \mapsto (P(t), Q(t))$ is birational onto $\overline{C}_i$ iff $\deg P = d_y$
\textup{(}equivalently iff $\deg Q = d_x$\textup{)}.
\end{stmt}
\begin{proof}
The map has some degree $e \ge 1$ onto $\overline{C}_i$ (its image is an irreducible curve contained in the irreducible
curve $\overline{C}_i$, and $P$ is non-constant). Then $\deg P = e \cdot \deg(x \text{ on } \tilde C_i) = e \cdot d_y$.
\end{proof}

\begin{stmt}{Lemma 2.6}[integrality of values of a rational function]
Let $P \in \Q(T)$ be non-constant, written as
$P(u/v) = A(u, v)/B(u, v)$ with $A, B \in \Z[u, v]$ coprime binary forms of the same degree $m$ \textup{(}homogenise numerator and
denominator in lowest terms to the common degree $m = \deg P$; a factor $v^k$ in $B$ records the pole at $T = \infty$\textup{)}.
Let $R := |\Res(A, B)| \ge 1$. For coprime $(u, v) \in \Z^2$ with $B(u, v) \ne 0$:
\textup{(i)} $P(u/v) \in \Z$ iff $B(u, v) \mid A(u, v)$ in $\Z$; \textup{(ii)} if $P(u/v) \in \Z$ then $|B(u, v)| \le R$.
Moreover \textup{(iii)} for any $(u, v) \ne (0,0)$ and $g \in \Z\setminus\{0\}$, $B(gu, gv) \mid A(gu, gv)$ iff $B(u, v) \mid A(u, v)$.
\end{stmt}
\begin{proof}
(i) is the definition of the value. (ii) $SA + TB = R u^{2m-1}$, $S'A + T'B = R v^{2m-1}$ (H4) show that
$\gcd(A(u,v), B(u,v))$ divides $R\cdot\gcd(u, v)^{2m-1} = R$; if $B \mid A$ then $|B(u,v)| = \gcd(A(u,v), B(u,v)) \le R$.
(iii) Both sides scale by $g^m$.
\end{proof}
Remark (from the exact tests). The proof of (ii) gives more than stated: if $B \mid A$ then
$|B(u, v)| = \gcd(A(u,v), B(u,v))$ divides $R$. So in D6 the values $k$ may be restricted to those with $c_1k^e \mid R_1$; this
is what \code{checks/genus0_decide.sage} runs (\texttt{div} mode) and it changes nothing in the proofs.

The bit-length of $R$ is polynomial in $m$ and $\log H(A,B)$; precisely $\log R \le 2m \log(2m) + 2m \log \max(H(A), H(B))$
by Hadamard; for the $P, Q$ of Lemma~2.8 below this is a polynomial in $s$.

\begin{stmt}{Lemma 2.7}[denominator forms with at most two distinct roots]
Let $P, Q \in \Q(T)$ be non-constant with
denominator forms $B, B' \in \Z[u, v]$ as in Lemma~2.6, and let $\Phi \in \Z[u, v]$ be the product of the distinct irreducible
factors of $B\cdot B'$ over $\Q$, so that $n := \deg \Phi$ is the number of distinct roots of $B B'$ in $\PP^1(\Qbar)$.
\textup{(a)} If $n = 1$: $\Phi = \ell$ is a linear form with coprime integer coefficients, $B = c_1 \ell^e$, $B' = c_2 \ell^{e'}$ with
$c_1, c_2 \in \Z\setminus\{0\}$, $e, e' \ge 1$. In \textup{(b)} and \textup{(c)} the factors $\ell_1, \ell_2, N$ are taken primitive \textup{(}coprime integer
coefficients\textup{)}, so that $c_1, c_2 \in \Z\setminus\{0\}$ by Gauss's lemma.
\textup{(b)} If $n = 2$ and $\Phi = \ell_1\ell_2$ with rational roots: $B = c_1 \ell_1^{e_1} \ell_2^{e_2}$, $B' = c_2 \ell_1^{e_1'} \ell_2^{e_2'}$, with
$\max(e_1, e_1') \ge 1$ and $\max(e_2, e_2') \ge 1$.
\textup{(c)} If $n = 2$ and $\Phi = N$ is irreducible over $\Q$ \textup{(}a quadratic form whose discriminant $\Delta$ is not a square\textup{)}: $B = c_1 N^e$,
$B' = c_2 N^{e'}$ with $e, e' \ge 1$.
\end{stmt}
\begin{proof}
$B$ is an integer form whose roots in $\PP^1(\Qbar)$ are a subset of the roots of $\Phi$; its irreducible factors over $\Q$
are among those of $\Phi$. A non-constant rational function has a pole, so $B$ and $B'$ are non-constant: this gives
$e, e' \ge 1$ in (a), the max conditions in (b) (every root of $\Phi$ is a root of $B$ or of $B'$), and in (c) the only
possible irreducible factor is $N$ itself, so $e, e' \ge 1$.
\end{proof}

\begin{stmt}{Lemma 2.8}[a birational parametrisation of small height]
Let $f_i$ be absolutely irreducible, $\delta \ge 2$,
$d_x, d_y \ge 1$, with $\tilde C_i$ of genus~$0$ and $\overline{C}_i$ having a non-singular rational point. Then there are $P, Q \in \Q(T)$,
birational onto $\overline{C}_i$, $\deg P = d_y$, $\deg Q = d_x$, whose numerators and denominators in lowest terms, scaled to
integer polynomials with jointly coprime coefficients, have all coefficients of absolute value $\le e^{\Pi(s)}$, where
$\Pi(s) := L_0 + L_2 + 30\delta^3$ with
\begin{gather*}
L_0 := 3\cdot10^7 \delta^{31} (\log 9 + (5\delta+4) \log \delta + H_i),\\
L_1 := s \bigl(2\delta(L_0 + \log(30\delta^3+1)) + H_i + \log s\bigr), \qquad L_2 := 4\delta L_1,
\end{gather*}
so $\Pi(s) \le 10^{15} s^{19}$ for all $s \ge 3$ \textup{(}$\delta \le \sqrt{2s}$, $H_i \le 3s$; the constant is crude\textup{)}.
\end{stmt}
\begin{proof}
By (H2) applied to the homogenisation $F$ of $f_i$ (coprime integer coefficients, $H(F) = e^{H_i}$), there are
$g_1, \ldots, g_4 \in \Q[T]$, $\deg g_j < 30\delta^3$, $\log H(g_j) < L_0$, with $(P_0, Q_0) := (g_1/g_2, g_3/g_4)$ a birational parametrisation.
Projective height controls each $g_j$ only up to a nonzero rational factor: write $g_j = \rho_j g_j'$ with $g_j' \in \Z[T]$
primitive (coprime coefficients, hence $\log H(g_j') < L_0$) and $\rho_j \in \Q^*$. Then $P_0 = \lambda_1 P'$, $Q_0 = \lambda_2 Q'$ with
$P' := g_1'/g_2'$, $Q' := g_3'/g_4'$ and $\lambda_1 = \rho_1/\rho_2$, $\lambda_2 = \rho_3/\rho_4 \in \Q^*$. It remains to bound $h(\lambda_1)$, $h(\lambda_2)$, or to replace
$(P_0, Q_0)$ by another small birational parametrisation.

Write $f_i = \sum_{(j,k)\in\Sigma} a_{jk} x^j y^k$ with $\Sigma$ the support. Case 1: the differences of pairs of exponent vectors in
$\Sigma$ span a rank-2 lattice $\Lambda_\Sigma \subset \Z^2$. The identity $f_i(\lambda_1P', \lambda_2Q') = 0$ in $\Q(T)$, multiplied by $g_2'^\delta g_4'^\delta$, says that
the vector $\mu^0 := (\lambda_1^j \lambda_2^k)_{(j,k)\in\Sigma}$ solves the homogeneous linear system
\[
\sum_{(j,k)\in\Sigma} a_{jk} \mu_{jk} \cdot g_1'^j g_2'^{\delta-j} g_3'^k g_4'^{\delta-k} = 0 \text{ in } \Z[T] \qquad \text{(one equation per power of $T$).}
\]
Its solution space $V$ is one-dimensional: a solution $\mu$ gives $G := \sum a_{jk} \mu_{jk} x^j y^k$ vanishing on the curve
$C' := (\lambda_1^{-1}, \lambda_2^{-1})\cdot C_i$ parametrised by $(P', Q')$; $C'$ is irreducible of degree $\delta$, defined by
$F'(x, y) := f_i(\lambda_1x, \lambda_2y)$, so $G$ is a scalar multiple of $F'$, i.e.\ $\mu \in \Q \mu^0$. The system has integer coefficients of
bit-size $\le 2\delta(L_0 + \log(30\delta^3+1)) + H_i$ (each is a coefficient of a product of $2\delta$ polynomials of height $< e^{L_0}$
and degree $< 30\delta^3$, times $a_{jk}$), and $|\Sigma| \le s$ unknowns; by Cramer's rule $V$ is spanned by an integer vector $\mu$
whose entries are minors of size $< s$, of bit-size $\le L_1 := s(2\delta(L_0 + \log(30\delta^3+1)) + H_i + \log s)$. All entries of
$\mu^0$ are nonzero, so $\mu = c \mu^0$ with $c \ne 0$ and every ratio $\mu_{j'k'}/\mu_{jk} = \lambda_1^{j'-j} \lambda_2^{k'-k}$ is a known rational of
height $\le 2L_1$. Choose two linearly independent difference vectors $w_1, w_2$ of exponents in $\Sigma$ (entries in $[-\delta, \delta]$) and
put $D := |\det(w_1, w_2)| \in [1, 2\delta^2]$. By Cramer, $(D, 0) = a w_1 + b w_2$ and $(0, D) = a' w_1 + b' w_2$ with integers
$|a|, |b|, |a'|, |b'| \le \delta$. Writing $r_i := \lambda_1^{(w_i)_1} \lambda_2^{(w_i)_2}$ for the two known ratios, $\lambda_1^D = r_1^a r_2^b$ and
$\lambda_2^D = r_1^{a'} r_2^{b'}$, so $h(\lambda_1) = h(\lambda_1^D)/D \le 2\delta \cdot 2L_1 = L_2$, and the same for $\lambda_2$. Then $P_0 = \lambda_1 g_1'/g_2'$ is a quotient of two
integer polynomials of height $\le e^{L_0 + L_2}$; reducing to lowest terms and dividing by the content, Gelfond's lemma
(the removed common factor has height $\ge 1$) raises the log-height by at most $30\delta^3$. So $(P_0, Q_0)$ itself has
numerators and denominators of height $\le e^{\Pi(s)}$, and $\deg P_0 = d_y$, $\deg Q_0 = d_x$ by Lemma~2.4(i).

Case 2: $\Lambda_\Sigma$ has rank $\le 1$, i.e.\ $\Sigma$ lies on a line. Then $f_i = x^{j_0} y^{k_0} G(x^p y^q)$ or $f_i = x^{j_0}y^{k_0}
G(x^p / y^q)$-type with $G$ univariate; absolute irreducibility and $d_x, d_y \ge 1$ force $f_i$ to be a binomial
$\alpha x^p - \beta y^q$ or $\alpha x^p y^q - \beta$ with $\gcd(p, q) = 1$ and $\alpha\beta \ne 0$ (a univariate $G$ of degree $\ge 2$ in the monomial would
split over $\Qbar$; a monomial factor is excluded by irreducibility). For $\alpha x^p = \beta y^q$ choose integers $u, v \ge 0$ with
$vp - uq = 1$ (possible since $\gcd(p,q) = 1$; take $v \in [0, q)$) and set $P = (\beta/\alpha)^v T^q$, $Q = (\beta/\alpha)^u T^p$: then
$\alpha P^p = \beta^{vp} \alpha^{1-vp} T^{pq} = \beta Q^q$, and $T = (Q/(\beta/\alpha)^u)^v (P/(\beta/\alpha)^v)^{-u}$ is a rational function of $(P, Q)$, so
the parametrisation is birational; $\deg P = q = d_y$, $\deg Q = p = d_x$. For $\alpha x^p y^q = \beta$ choose integers $u, v$ with
$vp + uq = 1$ and set $P = (\beta/\alpha)^v T^q$, $Q = (\beta/\alpha)^u T^{-p}$; then $P^p Q^q = \beta/\alpha$, and $T = (P/(\beta/\alpha)^v)^a (Q/(\beta/\alpha)^u)^b$
with $qa - pb = 1$. In both cases $u, v$ can be taken with $|u| \le p$, $|v| \le q$, and the heights are $\le (|u| + |v|) H_i \le 2\delta\cdot 3s \le \Pi(s)$.
\end{proof}

(The exact polynomial $\Pi$ is immaterial for Theorem~A: only its being a polynomial in $s$ with $\Pi(s) \le 10^{15} s^{19}$ enters
the running time, and even that is dominated by Step D4.)

\nsection{3}{The algorithm D}

Input $f \in \Z[x, y]$; let $s = s(f)$, $d = \deg f$.

\medskip\noindent\textbf{D0.} If $f = 0$: output YES (any point). If $f$ is a nonzero constant: NO.

\medskip\noindent\textbf{D1 (factor).} Factor $f$ over $\Q$: $f = c \cdot \prod f_i^{e_i}$, with $f_i \in \Z[x, y]$ irreducible over $\Q$, pairwise
non-associate, coprime coefficients. (Polynomial time by Lenstra/Kaltofen; or, by Lemma~2.1 and Gelfond, list
all $g \in \Z[x, y]$ with $\deg g \le d$ and $|\text{coefficients}| \le e^{2d} e^s$ and keep the irreducible divisors, in time
$2^{O(s^2)}$.) $f$ has an integer point iff some $f_i$ does. For each $f_i$ run D2--D6; output YES as soon as one does;
otherwise NO.

\medskip\noindent\textbf{D2 (univariate factor).} If $f_i \in \Z[x]$: YES iff $f_i$ has an integer root (test $|a| \le 1 + e^{H_i}$). Same for
$f_i \in \Z[y]$. Otherwise $d_x, d_y \ge 1$; continue.

\medskip\noindent\textbf{D3 (singular integer points).} Compute $S_i$ of Lemma~2.3. If $S_i \ne \emptyset$: YES.

\medskip\noindent\textbf{D4 (Siegel search).} (Only for $\delta \ge 2$; a factor of degree~$1$ goes straight to D5.) Set $B_i := \delta^{2^{420}}(H_i + 1)$ and
the integer box bound $\Bh_i := \delta^{2^{420}}(\lceil \log_2(1 + H(f_i))\rceil + 2) \ge (\log_2 e)\cdot B_i$. For every $a \in \Z$ with $|a| \le 2^{\Bh_i}$ (which
covers $|a| \le e^{B_i}$) compute the integer roots of $f_i(a, y) \in \Z[y]\setminus\{0\}$ by listing the Cauchy range; if $(a, b)$ is found: YES.

\medskip\noindent\textbf{D5 (parametrisation search).} If $\delta = 1$, $f_i = \alpha x + \beta y + \gamma$: YES iff $\gcd(\alpha, \beta) \mid \gamma$; (D6 is skipped). If $\delta \ge 2$:
list all pairs $(P, Q)$ of rational functions, $P = A_0/B_0$, $Q = A_0'/B_0'$ with $A_0, B_0, A_0', B_0' \in \Z[T]$, $\gcd(A_0, B_0) = 1$,
$\gcd(A_0', B_0') = 1$, $\max(\deg A_0, \deg B_0) = d_y$, $\max(\deg A_0', \deg B_0') = d_x$, all coefficients of absolute value
$\le e^{\Pi(s)}$, such that $f_i(P(T), Q(T)) = 0$ in $\Q(T)$
(clear denominators and compare coefficients). If none exists: $f_i$ has no integer point (go to the next factor).
Otherwise fix the first one found and go to D6. (By Lemma~2.5 any pair in the list is a birational
parametrisation.)

\medskip\noindent\textbf{D6 (places at infinity and the infinite case).} Form the coprime denominator and numerator forms $A, B$ (degree
$m = d_y$) and $A', B'$ (degree $m' = d_x$) of $P$ and $Q$ (Lemma~2.6), $R_1 := |\Res(A,B)|$, $R_2 := |\Res(A',B')|$, and $\Phi$, $n$ as in
Lemma~2.7. If $n \ge 3$: $f_i$ has no integer point (next factor). If $n \le 2$, decide as follows and output YES iff a
pair $(u, v) \in \Z^2 \setminus \{0\}$ is found with $B(u,v) \ne 0$, $B(u,v) \mid A(u,v)$, $B'(u,v) \mid A'(u,v)$ (then $t = u/v$ gives the integer
point $(P(t), Q(t))$; the algorithm outputs it):
\begin{itemize}
\item \textbf{$\boldsymbol{n = 1}$}, $\Phi = \ell = \alpha u + \beta v$, $B = c_1\ell^e$, $B' = c_2\ell^{e'}$ (Lemma~2.7(a)). For each integer $k$ with $1 \le |k| \le R_1$:
  the solutions of $\ell(u, v) = k$ are $(u_k + \beta j, v_k - \alpha j)$, $j \in \Z$, with $(u_k, v_k)$ from the extended Euclidean
  algorithm; the conditions $c_1k^e \mid A(u,v)$ and $c_2k^{e'} \mid A'(u,v)$ depend only on $j \bmod M_k := \lcm(|c_1k^e|, |c_2k^{e'}|)$;
  test every $j \in [0, M_k)$.
\item \textbf{$\boldsymbol{n = 2}$ split}, $\Phi = \ell_1\ell_2$ (Lemma~2.7(b)). For each $(k_1, k_2)$ with $1 \le |k_1|, |k_2| \le R := \max(R_1, R_2)$: solve
  $\ell_1(u,v) = k_1$, $\ell_2(u,v) = k_2$ over $\Q$; if $(u, v) \in \Z^2$, test the two divisibilities.
\item \textbf{$\boldsymbol{n = 2}$ non-split}, $\Phi = N$ (Lemma~2.7(c)), $B = c_1N^e$, $B' = c_2N^{e'}$. For each $k$ with $1 \le |k| \le R_1$, let
  $M_k := \lcm(|c_1k^e|, |c_2k^{e'}|)$; for each class $(u_0, v_0) \in [0, M_k)^2$ with $c_1k^e \mid A(u_0,v_0)$ and $c_2k^{e'} \mid A'(u_0,v_0)$,
  decide by the procedure Dec of Theorem~B (Part~II \S3; input $N, k, M_k, (u_0, v_0)$) whether
  $N(u, v) = k$ has a solution $(u, v) \equiv (u_0, v_0) \pmod{M_k}$, i.e.\ whether $N(u_0 + M_k U, v_0 + M_k V) = k$ has a solution
  $(U, V) \in \Z^2$. If yes for some $(k, u_0, v_0)$: then such $(u, v)$ is the required pair. Remark: Theorem~A only decides
  here; the solution found by Dec is an element $\pm g\cdot S^*U^kL_jS_n^{-1}e_1$ of a unit orbit known modulo $M_k$ only, and
  writing it out in full would take $2^{2^{\mathrm{poly}(s)}}$ bits (the fundamental automorph $U$ has $2^{\mathrm{poly}(s)}$ bits).
\end{itemize}

\nsection{4}{Proof of Theorem A}

\textbf{Soundness.} Every YES in D0--D6 exhibits an integer point of $f$: D2--D4 directly; D5 ($\delta = 1$) by the linear
case; D6 by Lemma~2.4(iv) and Lemma~2.6(i): the pair $(u, v)$ has $B(u,v) \ne 0$ (in each case $B(u,v)$ is a nonzero
multiple of a power of $k \ne 0$ or of nonzero $k_1, k_2$), so $t = u/v \in \PP^1(\Q)$ is not a pole of $P$; $B \mid A$ and $B' \mid A'$ give
$P(t), Q(t) \in \Z$; and $f_i(P(t), Q(t)) = 0$.

\textbf{Completeness.} Suppose $f$ has an integer point. Then some $f_i$ has one, say $(a, b)$; fix that $i$.
If $f_i$ is univariate, D2 finds a point. Otherwise $d_x, d_y \ge 1$. If $(a, b)$ is a singular point of $C_i$, D3 finds a
point (Lemma~2.3). Otherwise $(a, b)$ is a non-singular rational point of $C_i$, so $f_i$ is absolutely irreducible
(Lemma~2.2). Let $(g_i, n_i)$ be its genus and number of places at infinity.
\begin{itemize}
\item If $2g_i + n_i > 2$: (H1) applies to $G = f_i$ (irreducible over $\Qbar$, total degree $\le \delta$, coefficient heights $\le H_i$,
  $2g + n > 2$) and the point $(a, b)$, whose coordinates are integers, hence $v$-integral for every prime $v$. It gives
  $\log \max(1,|a|) \le B_i$, so $|a| \le e^{B_i}$ and D4 finds a point.
\item If $2g_i + n_i \le 2$: then $g_i = 0$ and $n_i \le 2$ ($n_i \ge 1$ since $x$ is non-constant). If $\delta = 1$, D5 decides correctly.
  If $\delta \ge 2$: $\overline{C}_i$ has a non-singular rational point $(a, b)$, so Lemma~2.8 gives a birational parametrisation within
  the search box of D5, and D5 fixes some birational $(P, Q)$ (Lemma~2.5). By Lemma~2.4(ii) the $n$ computed in D6 is
  $n_i \le 2$. By Lemma~2.4(iii) there is $t \in \PP^1(\Q)$ with $(P(t), Q(t)) = (a, b)$, $P$ and $Q$ regular at $t$; write
  $t = u/v$ with $(u, v)$ coprime ($t = \infty$ is $(1, 0)$). Then $B(u,v) \ne 0$, $B(u,v) \mid A(u,v)$ and $B'(u,v) \mid A'(u,v)$ (Lemma~2.6(i)),
  and $|B(u,v)| \le R_1$, $|B'(u,v)| \le R_2$ (Lemma~2.6(ii)). In case $n = 1$, $k := \ell(u,v)$ satisfies $|k|^e \le |c_1 k^e| \le R_1$ so
  $1 \le |k| \le R_1$, and $(u, v)$ is one of the pairs tested for this $k$. In case $n = 2$ split, $k_1 := \ell_1(u,v)$,
  $k_2 := \ell_2(u,v)$ are nonzero integers with $|k_1|, |k_2| \le R$ (if $e_1 \ge 1$ then $|k_1|^{e_1} \le |B(u,v)| \le R_1$ since the other
  factors are nonzero integers; else $e_1' \ge 1$ and use $B'$), and $(u, v)$ is recovered from $(k_1, k_2)$. In case $n = 2$
  non-split, $k := N(u,v)$ satisfies $1 \le |k| \le R_1$, $(u, v) \bmod M_k$ is one of the admissible classes, and
  $N(u_0 + M_kU, v_0 + M_kV) = k$ is solvable, so Dec answers yes (Theorem~B). In every case D6 outputs YES.
\end{itemize}

So $D$ outputs YES iff $f$ has an integer point.

\textbf{Running time} (explicit; the counts are in Part~IV and, for the non-split case,
Part~II \S4). Model: a three-tape Turing machine; an elementary operation on $\beta$-bit integers costs
$\le \beta^4$ steps. All numbers handled in D1--D3, D5, D6 have bit-length polynomial in $s$, and the numbers of candidates
listed are $2^{\mathrm{poly}(s)}$, each polynomial explicit: D1 (factoring by search) $\le 2^{12s^2}$; D0 $\le 2^{21s}$; per factor, D2 $\le 2^{22s}$,
D3 $\le 2^{51s^2}$ (the $a$'s by Lemma~2.3, the roots $b$ by the Cauchy range), D5 $\le 2^{6.8 s \Pih(s)}$ with $\Pih := \log X \le 10^{15}s^{19}$,
$X \ge e^{\Pi(s)}$ the integer search box the algorithm computes (Part~IV \S0.3), D6 bookkeeping $\le 2^{4.33\Pih}$, D6 with $n = 1$ $\le 2^{9.1 s \Pih}$ and split $\le 2^{4.8 s \Pih}$, and D6 non-split
$\le 2^{261 s \Pih}$ by Theorem~B ($2R_1M_k^2$ calls to Dec, each $\le 2^{20\ell+60}$ with $\ell \le 11s\Pih$; $\Pih$ because D5's box is $e^{\Pih}$). Summing over the $\le 0.8165 s$
factors: every step other than D4 together costs at most $2^{P(s)}$ with $P(s) := 10^{18} s^{20}$, for all $s \ge 3$.
D4 (run only for $\delta \ge 2$) searches the integer box $|a| \le 2^{\Bh_i}$ with $\Bh_i := \delta^{2^{420}}(\lceil\log_2(1 + H(f_i))\rceil + 2) \ge (\log_2 e)B_i$,
computed exactly, so every $a$ with $|a| \le e^{B_i}$ is tried; for each $a$ the integer roots $b$ of $f_i(a, y) \ne 0$ are found by
listing the Cauchy range $|b| \le 1 + H(f_i(a, y))$, of $\log_2$-size $\le \delta\Bh_i + 5s$. Per factor this costs $\le 2^{E_4(s)}$ with
$E_4(s) \le 6.5 s^2(2s)^{2^{419}}$, and over all factors $\le 2^{6.6 s^2(2s)^{2^{419}}}$ (Part~IV \S3a);
since $\log_2(6.6 s^2(2s)^{2^{419}}) \le 2^{420} \log_2 s - 1$ for all $s \ge 3$ (the margin is $2^{419}(\log_2 s - 1) \ge 0.58\cdot2^{419}$), D4
costs at most $2^{s^{2^{420}}/2} \le 2^{s^{2^{420}}}$. Finally $P(s) + 1 \le s^{2^{420}}$ for $s \ge 3$ ($\log_2(10^{18}s^{20} + 1) \le 60 + 20 \log_2 s
\le 2^{420} \log_2 s$), hence
\[
T(f) \le 2^{s^{2^{420}}} + 2^{P(s)} \le 2^{s^{2^{420}} + 1} \le 2^{s^{2^{420} + 1}} \qquad \text{for every input of size } s \ge 3,
\]
which is the plain form with $c' = 2^{420} + 1$; and $T(f) = O(2^{s^{2^{420}}})$ with the constant $2$, for $s \ge 3$, and a
constant covering the finitely many inputs of size $s < 3$ (at most two monomials, degree $\le 1$, $|\text{coefficients}| \le e^3$).
No constant is left unspecified.\qed

\nsection{5}{What is used beyond the inputs, and the reading \texorpdfstring{$(2^s)^c$}{(2\textasciicircum s)\textasciicircum c}}

Theorem~A uses (H1) exactly in the form stated in \S1: $K = \Q$, $S = \emptyset$, $G = f_i$. It uses
(H2) for existence only (the algorithm searches), and (G) once, inside Theorem~B (Part~II, Lemma~B2).
Nothing else is imported.

The reading $(2^s)^c$ (time $2^{O(s)}$) is not obtained: D4's exponent is $B_i = \delta^{2^{420}}(H_i+1)$, polynomial but not
linear in $s$, and (H1) gives nothing better. A $2^{O(s)}$ algorithm would need a height bound $O(s)$ for integral
points, i.e.\ the Lang--Stark-type linear bound Smale mentions, which no input here provides.

\npart{II}{The non-split case of D6 with explicit constants (Theorem B)}

Step D6's non-split case of Theorem~A (Part~I \S3--\S4) could be decided by Lagarias's decision procedure for binary quadratic equations (his Theorem~1.4, called (H3) below), whose running time $O(2^{c_1L})$ has unspecified constants. Here it is decided instead by an explicit procedure whose only external
input is Gauss's theorem on the transformations between forms of the principal cycle, in the formulation of
Lagarias, arXiv math/0611209v2, Proposition~5.1 (Mathews 1892, Arts.~88--89, pp.~95--97, state the same for a general primitive form: the automorph derived from the period is the
fundamental one, all automorphs are its powers, all substitutions between two equivalent forms are the powers of
the fundamental automorph times one of them). Everything else is proved here or in
Part~III.

\nsection{0}{The problem and the statement}

\begin{stmt}{Problem $P(N, k, M, u_0, v_0)$}
Given $N = \alpha u^2 + \beta uv + \gamma v^2 \in \Z[u, v]$ primitive \textup{(}$\gcd(\alpha, \beta, \gamma) = 1$\textup{)} with
$\Delta := \beta^2 - 4\alpha\gamma$ not a square \textup{(}so $N$ is irreducible over $\Q$; $\Delta$ may be negative\textup{)}, $k \in \Z\setminus\{0\}$, $M \ge 1$ and $(u_0, v_0) \in \Z^2$ with
$0 \le u_0, v_0 < M$ \textup{(}the class is given by its reduced representatives\textup{)}: decide whether there is $(u, v) \in \Z^2$ with $N(u, v) = k$ and $(u, v) \equiv (u_0, v_0) \pmod M$.
\end{stmt}
This is exactly what D6's non-split case asks of (H3), with $N$ the irreducible quadratic factor of the denominator
forms, $k$ the value of $N$, $M = M_k$ and $(u_0, v_0)$ an admissible class (Part~I D6).

\begin{stmt}{Theorem B}
Let $h := \max(|\alpha|, |\beta|, |\gamma|, |k|, M)$ and $\ell := \lfloor \log_2 h\rfloor + 1$ \textup{(}$0 \le u_0, v_0 < M$ as in $P$\textup{)}. $P(N, k, M, u_0, v_0)$ is decided by the
procedure of \S3 in at most $2^{20\ell + 60}$ steps of a three-tape Turing machine, with no constant left unspecified.
The procedure uses, besides elementary arithmetic, only Gauss's theorem \textup{(G)} below.
\end{stmt}

Consequence for Theorem~A (\S4): with Theorem~B in place of (H3), every step of the algorithm $D$ has an explicit
time bound, and the running time is at most $2^{s^{2^{420} + 1}}$ for every input of size $s \ge 3$ (Part~I \S4).

\nsection{1}{Conventions (Lagarias, \S4--5)}

A form $[a, 2b, c]$ is $ax^2 + 2bxy + cy^2$ with $a, b, c \in \Z$; its determinant is $D = b^2 - ac$. For $S \in \SL(2, \Z)$ write
$Q\circ S$ for the form $x \mapsto Q(Sx)$ (Lagarias: $S^\T QS = Q\circ S$, ``$Q \sim Q\circ S$ via $S$''). $(Q\circ S)\circ S' = Q\circ(SS')$; $(Q\circ S)(e_1) = Q(S e_1)$, where
$e_1 = (1, 0)^\T$; $Q\circ(-S) = Q\circ S$. For $D > 0$ not a square, $Q = [a, 2b, c]$ is \emph{reduced} iff $0 < b < \sqrt D$ and
$\sqrt D - b < |a| < \sqrt D + b$ (Def.~4.1); then also $\sqrt D - b < |c| < \sqrt D + b$ (4.26), so $|a|, |c| < 2\sqrt D$. The identity form is
$I = I_D := [1, 0, -D]$; the reduced identity form is $\It = \It_D := [1, 2\lambda, \mu]$ with $\lambda := \lfloor\sqrt D\rfloor$, $\mu := \lambda^2 - D$, and
$I\circ S^* = \It$ with $S^* := \m{1}{\lambda}{0}{1}$ (Def.~4.2, (4.29)).

\emph{Right neighbour} (5.1)--(5.2): for a reduced $Q_1 = [a_1, 2b_1, c_1]$, its right neighbour is $Q_2 := Q_1\circ S$ with
$S = \m{0}{1}{-1}{\lambda}$ and $\lambda \in \Z$ determined by $-\sqrt D - b_1 < \lambda c_1 < -\sqrt D - b_1 + |c_1|$. Explicitly $Q_2 = [c_1, 2b_2, c_2]$ with
$b_2 = -b_1 - \lambda c_1 \in (\sqrt D - |c_1|, \sqrt D)$ and $c_2 = (b_2^2 - D)/c_1 \in \Z$. (Lemma~B4(i) below: $Q_2$ is reduced.)

\emph{Principal cycle} (\S5.1): $Q^{(0)} := \It$, $Q^{(j)} :=$ right neighbour of $Q^{(j-1)}$, $S^{(j)}$ the matrix taking $Q^{(j-1)}$ to
$Q^{(j)}$, $L_j := S^{(1)}\cdots S^{(j)}$, so $\It\circ L_j = Q^{(j)}$ (5.3). $2p :=$ the least $k \ge 1$ with $Q^{(k)} = \It$ (Lagarias: it
exists; Lemma~B4(ii) below gives $2p \le 4D$). $U := L_{2p}$, the fundamental automorph: $\It\circ U = \It$.

\medskip\noindent\textbf{(G) Gauss's theorem (Lagarias, Proposition 5.1, quoted verbatim).} ``Let $\It \sim Q$ via $T$ where $Q$ is reduced. Then
there is some $j$ with $1 \le j \le 2p$ such that $Q = Q^{(j)}$. Furthermore there is an integer $k$ such that
$T = \pm U^k L_j = \pm L_{j+2kp}$.'' Lagarias attributes it to Gauss and cites Mathews [Arts.~76, 88] and Venkov. Used
here for $D = \Delta > 0$ only. Evidence: published, classical (Gauss, Disquisitiones Arts.~183--193); read, not re-proved.

\nsection{2}{Lemmas}

\begin{stmt}{Lemma B1}[conversion to the norm form]
Let $N, k, M, u_0, v_0$ be as in $P$ with $\alpha \ne 0$ \textup{(}automatic: $\alpha = 0$ would make
$N = v(\beta u + \gamma v)$ reducible\textup{)}. Put $K := 4\alpha k$, $M' := 2|\alpha|M$, $X_0 := 2\alpha u_0 + \beta v_0$, $Y_0 := v_0$, and
$C := \{(\xi, \eta) \in (\Z/M')^2 : \eta \equiv Y_0 \pmod M,\ \xi - \beta\eta \equiv X_0 - \beta Y_0 \pmod{M'}\}$, a set of $2|\alpha|$ classes. Then $P(N, k, M, u_0, v_0)$
holds iff there is $(X, Y) \in \Z^2$ with $X^2 - \Delta Y^2 = K$ and $(X \bmod M', Y \bmod M') \in C$. More precisely $\Phi(u, v) :=
(2\alpha u + \beta v, v)$ is a bijection from the solutions of $P$ onto the solutions of the right-hand side, with inverse
$(X, Y) \mapsto ((X - \beta Y)/(2\alpha), Y)$. \textup{[}Identity: $4\alpha N(u, v) = (2\alpha u + \beta v)^2 - \Delta v^2$.\textup{]}
\end{stmt}

\begin{stmt}{Lemma B2}[the solutions of $X^2 - DY^2 = K$ are finitely many $U$-orbits; the crux]
Let $D > 0$ be a non-square and
$K \ne 0$. For $g \ge 1$ with $g^2 \mid K$ put $m := K/g^2$; for $n \in [0, |m|)$ with $n^2 \equiv D \pmod m$ put $Q_n := [m, 2n, (n^2 - D)/m]$
\textup{(}determinant $D$\textup{)}, let $\rho^*(Q_n) = Q_n\circ S_n$ be its reduction \textup{(}Lemma~B3\textup{)}, and if $\rho^*(Q_n) = Q^{(j)}$ for some
$1 \le j \le 2p$ put $j(n) := j$ \textup{(}unique by Lemma~B4(iii)\textup{)} and
\[
O_{g,n} := \{ \pm g \cdot S^* U^k L_{j(n)} S_n^{-1} e_1 : k \in \Z \} \subset \Z^2.
\]
Then $\{(X, Y) \in \Z^2 : X^2 - DY^2 = K\}$ is exactly the union of the $O_{g,n}$ over the pairs $(g, n)$ for which $\rho^*(Q_n)$
lies in the principal cycle. \textup{(}Proof in \S3; uses \textup{(G)} once.\textup{)}
\end{stmt}

\begin{stmt}{Lemma B3}[an explicit reduction operator]
Let $D > 0$ be a non-square and $Q = [a, 2b, c]$ of determinant $D$
\textup{(}so $c \ne 0$\textup{)}. Define $\rho(Q) := Q\circ S_\lambda = [c, 2b', c']$ with $S_\lambda := \m{0}{1}{-1}{\lambda}$, where $b' \equiv -b \pmod c$ is chosen as
\[
|b'| \le |c|/2 \ \text{ if } |c| > \sqrt D, \qquad \text{and} \qquad \sqrt D - |c| < b' < \sqrt D \ \text{ if } |c| < \sqrt D,
\]
$\lambda := -(b + b')/c \in \Z$ and $c' := (b'^2 - D)/c \in \Z\setminus\{0\}$. Then: \textup{(i)} if $|c| \ge 2\sqrt{D/3}$ then $|c'| \le (3/4)|c|$;
\textup{(ii)} if $\sqrt D < |c| < 2\sqrt{D/3}$ then $|c'| < \sqrt D$; \textup{(iii)} if $|c| < \sqrt D$ then $\rho(Q)$ is reduced. Hence $\rho^t(Q)$ is reduced for
some $t \le 2.41\cdot\log_2 \max(1, |c|) + 3$, every form $[a', 2b', c']$ met has $|a'|, |b'|, |c'| \le W := \max(|a|, |b|, |c|, D)$ \textup{(}``coefficients'' means $a, b, c$
throughout, never $2b$\textup{)}, every $\lambda$ used has $|\lambda| \le W + \sqrt D + 1$, and $S_\lambda^{-1} = \m{\lambda}{-1}{1}{0}$. Write $\rho^*(Q) := \rho^t(Q)$ for the first reduced
iterate and $S_Q := S_{\lambda_1}\cdots S_{\lambda_t}$, so $\rho^*(Q) = Q\circ S_Q$.
\end{stmt}

\begin{stmt}{Lemma B4}[the principal cycle]
$D > 0$ non-square. \textup{(i)} The right neighbour of a reduced form is reduced, so
every $Q^{(j)}$ is reduced, and the $\lambda$ of \textup{(5.2)} satisfies $|\lambda| < 2\sqrt D + 1$.
\textup{(ii)} There are at most $4D$ reduced forms of determinant $D$; hence the cycle closes: $2p \le 4D$.
\textup{(iii)} $Q^{(1)}, \ldots, Q^{(2p)}$ are pairwise distinct.
\textup{(iv)} All coefficients of all $Q^{(j)}$ are $< 2\sqrt D$ in absolute value.
\end{stmt}

\begin{stmt}{Lemma B5}[orders in $\SL(2, \Z/M')$]
$|\SL(2, \Z/M')| \le M'^3$. Hence for $\bar U := U \bmod M'$ there is $\omega \le M'^3$ with
$\bar U^\omega = 1$, and $\{\bar U^k : k \in \Z\} = \{\bar U^k : 0 \le k < \omega\}$.
\end{stmt}

Lemmas B1, B3, B4, B5 are elementary; their proofs are in Part~III. Lemma~B2 and Theorem~B are proved below.

\nsection{3}{Proof of Lemma B2, the procedure, and the proof of Theorem B}

\begin{proof}[Proof of Lemma B2]
Throughout, $D > 0$ is a non-square, $K \ne 0$, and $e_1 = (1, 0)^\T$.

($\supseteq$) Let $(g, n)$ be a pair with $g \ge 1$, $g^2 \mid K$, $m = K/g^2$, $0 \le n < |m|$, $n^2 \equiv D \pmod m$, and $\rho^*(Q_n) = Q^{(j)}$ with
$j = j(n)$. Fix $k \in \Z$ and a sign, and put $T := \pm U^k L_j S_n^{-1} \in \SL(2, \Z)$. Then
\[
\It\circ T = \It\circ(U^k L_j S_n^{-1}) = ((\It\circ U^k)\circ L_j)\circ S_n^{-1} = (\It\circ L_j)\circ S_n^{-1} = Q^{(j)}\circ S_n^{-1} = (Q_n\circ S_n)\circ S_n^{-1} = Q_n,
\]
using $Q\circ(-S) = Q\circ S$, $\It\circ U = \It$ (so $\It\circ U^k = \It$ for all $k \in \Z$, also negative, since $\It\circ U^{-1} = (\It\circ U)\circ U^{-1} = \It$),
$\It\circ L_j = Q^{(j)}$ (5.3) and $\rho^*(Q_n) = Q_n\circ S_n$. Hence $I\circ(S^*T) = (I\circ S^*)\circ T = \It\circ T = Q_n$, and evaluating at $e_1$:
$I(S^*T e_1) = Q_n(e_1) = m$. So $(X, Y) := g\cdot S^*T e_1$ satisfies $X^2 - DY^2 = I(X, Y) = g^2 m = K$. Thus $O_{g,n}$ consists of
solutions.

($\subseteq$) Let $(X, Y) \in \Z^2$ with $X^2 - DY^2 = K$. Since $K \ne 0$, $(X, Y) \ne (0, 0)$; put $g := \gcd(X, Y) \ge 1$ and $(x_1, y_1) :=
(X/g, Y/g)$, coprime. Then $I(x_1, y_1) = K/g^2 =: m$ is an integer, so $g^2 \mid K$, and $m \ne 0$. Choose $x_2, y_2 \in \Z$ with
$x_1y_2 - x_2y_1 = 1$ (B\'ezout) and put $T_0 := \m{x_1}{x_2}{y_1}{y_2} \in \SL(2, \Z)$. The form $I\circ T_0$ has first coefficient
$(I\circ T_0)(e_1) = I(x_1, y_1) = m$; write $I\circ T_0 = [m, 2n_0, l_0]$. For $t \in \Z$, the matrix $T_0\cdot\m{1}{t}{0}{1} = \m{x_1}{x_2+tx_1}{y_1}{y_2+ty_1}$
is in $\SL(2, \Z)$ with the same first column, and $[m, 2n_0, l_0]\circ\m{1}{t}{0}{1} = m(x + ty)^2 + 2n_0(x + ty)y + l_0y^2 =
[m, 2(n_0 + tm), l_0 + 2n_0t + mt^2]$. Choose $t$ with $n := n_0 + tm \in [0, |m|)$ and let $T_1 := T_0\m{1}{t}{0}{1}$, so
$I\circ T_1 = [m, 2n, l]$ for some $l \in \Z$, with first column $T_1e_1 = (x_1, y_1)^\T$. The determinant is preserved by $\SL(2, \Z)$
($\det(S^\T QS) = \det Q$), so $n^2 - ml = D$: hence $n^2 \equiv D \pmod m$, $l = (n^2 - D)/m$, and $I\circ T_1 = Q_n$ with $Q_n$ as in the
statement. Now put $T := (S^*)^{-1}T_1$; then $\It\circ T = (I\circ S^*)\circ (S^*)^{-1}T_1 = I\circ T_1 = Q_n$, and
$\It\circ(T S_n) = Q_n\circ S_n = \rho^*(Q_n)$, which is reduced (Lemma~B3). By (G) applied to the matrix $TS_n \in \SL(2, \Z)$ and the
reduced form $\rho^*(Q_n)$: there is $j \in [1, 2p]$ with $\rho^*(Q_n) = Q^{(j)}$, so $j = j(n)$ and the pair $(g, n)$ is one of those
in the statement, and there is $k \in \Z$ with $TS_n = \pm U^k L_j$. Therefore $T_1 = S^*T = \pm S^*U^k L_j S_n^{-1}$ and
\[
(X, Y)^\T = g\cdot(x_1, y_1)^\T = g\cdot T_1e_1 = \pm g\cdot S^*U^k L_j S_n^{-1} e_1 \in O_{g,n}. \qedhere
\]
\end{proof}

Remarks. (a) (G) is used exactly once, in ($\subseteq$), for the matrix $TS_n$ and the reduced form $\rho^*(Q_n)$. (b) The pairs
$(g, n)$ with $\rho^*(Q_n)$ outside the principal cycle contribute nothing: by (G) no $T$ has $\It\circ T = \rho^*(Q_n)$, hence none
has $\It\circ T = Q_n$ (else $\It\circ(TS_n) = \rho^*(Q_n)$). (c) Nothing in the proof requires $m > 0$; the roots $n$ run over $[0, |m|)$.
(d) For $m$ with $|m| = 1$, $n = 0$ and $Q_n = [m, 0, -mD]$.

\medskip\noindent\textbf{The procedure $\mathrm{Dec}(N, k, M, u_0, v_0)$.} Input as in $P$ (so $0 \le u_0, v_0 < M$); $h$, $\ell$ as in Theorem~B.
\begin{itemize}
\item \textbf{Step 0.} $\Delta := \beta^2 - 4\alpha\gamma$ ($|\Delta| \le 5h^2$). $\alpha \ne 0$ (Lemma~B1).
\item \textbf{Step 1 ($\boldsymbol{\Delta < 0}$).} From $4\alpha N(u, v) = (2\alpha u + \beta v)^2 - \Delta v^2$, a solution has $|\Delta|v^2 \le 4|\alpha||k|$, so $|v| \le 2h$. For each
  $v \in [-2h, 2h]$: $r^2 := \Delta v^2 + 4\alpha k$; if $r^2 < 0$ or not a square, next $v$; else for each of $u = (-\beta v \pm r)/(2\alpha)$ that is an
  integer, test $u \equiv u_0$, $v \equiv v_0 \pmod M$; YES if a test passes. After the loop: NO. (Every solution $(u, v)$ is met:
  it has $|v| \le 2h$ and satisfies $\alpha u^2 + \beta vu + \gamma v^2 - k = 0$, whose roots in $u$ are $(-\beta v \pm r)/(2\alpha)$.)
\item \textbf{Step 2 ($\boldsymbol{\Delta > 0}$; write $\boldsymbol{D := \Delta}$).} $K := 4\alpha k$, $M' := 2|\alpha|M$, $X_0 := 2\alpha u_0 + \beta v_0$, $Y_0 := v_0$; the test ``$(\xi, \eta) \in C$'' is
  $\eta \equiv Y_0 \pmod M$ and $\xi - \beta\eta \equiv X_0 - \beta Y_0 \pmod{M'}$ (Lemma~B1). Bars denote reduction modulo $M'$.
  \begin{itemize}
  \item \textbf{2a (cycle).} $\lambda_0 := \lfloor\sqrt D\rfloor$, $\It := [1, 2\lambda_0, \lambda_0^2 - D]$, $\bar S^* := \m{1}{\lambda_0}{0}{1} \bmod M'$. For $j = 1, 2, \ldots$: $Q^{(j)} :=$ right
    neighbour of $Q^{(j-1)}$ by (5.1)--(5.2), $\bar L_j := \bar L_{j-1} \bar S^{(j)}$; stop at the first $j = 2p$ with $Q^{(j)} = \It$
    ($2p \le 4D$ by Lemma~B4(ii)). Keep the list $(Q^{(j)}, \bar L_j)_{1\le j\le 2p}$; $\bar U := \bar L_{2p}$.
  \item \textbf{2b (order).} $\omega :=$ least $\omega \ge 1$ with $\bar U^\omega = 1$ in $\SL(2, \Z/M')$; $\omega \le M'^3$ (Lemma~B5).
  \item \textbf{2c (orbits).} For $g = 1, \ldots, \lfloor\sqrt{|K|}\rfloor$ with $g^2 \mid K$: $m := K/g^2$. For $n = 0, \ldots, |m| - 1$ with $m \mid n^2 - D$:
    $Q_n := [m, 2n, (n^2 - D)/m]$; compute $\rho^*(Q_n)$ and $\bar S_n^{-1} = \bar S_{\lambda_t}^{-1} \cdots \bar S_{\lambda_1}^{-1}$ by Lemma~B3
    ($S_\lambda^{-1} = \m{\lambda}{-1}{1}{0}$); find $j$ with $Q^{(j)} = \rho^*(Q_n)$ in the list; if there is none, next $n$. Else
    $w_0 := \bar L_j \bar S_n^{-1} \bar e_1$, and for $k = 0, \ldots, \omega - 1$: if $g\cdot\bar S^*w_k \in C$ or $-g\cdot\bar S^*w_k \in C$ then YES; $w_{k+1} := \bar U w_k$.
  \item \textbf{2d.} NO.
  \end{itemize}
\end{itemize}

\begin{proof}[Proof of Theorem B]
\emph{Correctness.} Step~1 is justified in its description. In Step~2, by Lemma~B1, $P$ holds iff
some $(X, Y) \in \Z^2$ with $X^2 - DY^2 = K$ has $(\bar X, \bar Y) \in C$. By Lemma~B2 the solutions are the union of the $O_{g,n}$ over the
pairs $(g, n)$ with $\rho^*(Q_n)$ in the principal cycle, which are exactly the pairs for which 2c finds a $j$ (the list
holds all of $Q^{(1)}, \ldots, Q^{(2p)}$; $j$ is unique by Lemma~B4(iii)). The residues modulo $M'$ of the elements of $O_{g,n}$
are $\pm g\cdot\bar S^*\bar U^k \bar L_j \bar S_n^{-1} \bar e_1$ for $k \in \Z$, and by Lemma~B5 these are the vectors $\pm g\cdot\bar S^*w_k$, $0 \le k < \omega$, tested in 2c.
Membership of a residue class in $C$ is what 2c tests. So Dec answers YES iff $P$ holds.

\emph{Sizes.} $h < 2^\ell$. Every integer stored is at most $25h^6$ in absolute value, and every intermediate product of two of
them ($b'^2$, $c^2$ in the tests of Lemma~B3, $\lambda c$) is at most $625h^{12} < 2^{12\ell+10}$; the stored ones: in Step~1, $|\Delta v^2 + 4\alpha k| \le 24h^4$ and
$|u|, |v| \le 24h^4$; in Step~2, $D \le 5h^2$, $|K| \le 4h^2$, $M' \le 2h^2$, residues $< M'$; cycle forms have coefficients $< 2\sqrt D \le 5h$
and their $\lambda < 2\sqrt D + 1 \le 6h$ (Lemma~B4(i),(iv)); in 2c, $|m| \le 4h^2$, $n < |m|$, $|l| = |n^2 - D|/|m| \le 16h^4 + 5h^2 \le 21h^4$, so
every form met in the reduction of $Q_n$ has coefficients $\le W \le 21h^4$ and every $\lambda$ there has $|\lambda| \le 21h^4 + 3h + 1 \le 25h^4$
(Lemma~B3); the counters $g, n, j, k, \omega$ are $\le 8h^6$. Hence all integers, intermediate products included, have bit-length
$\beta \le 12\ell + 10 \le 22\ell$.

\emph{Count of elementary operations} (addition, multiplication, division with remainder, comparison, integer square
root, each on integers of $\le \beta$ bits). Let $c_0 := 100$, a bound for the number of such operations in one neighbour
step with its matrix product modulo $M'$, in one reduction step with its inverse-matrix product, in one test of 2c for
one $k$ (matrix-vector product, two sign tests of two congruences each), in one list comparison, and in one $v$ of
Step~1. Step~1: $\le (4h + 1)c_0$. Step~2a: $\le 4D \le 20h^2$ neighbour steps, $\le 20h^2c_0$. Step~2b: $\le 8h^6c_0$. Step~2c: at most
$2h$ values of $g$ and $4h^2$ values of $n$, so $\le 8h^3$ pairs; for each pair: $\le 2.41\cdot\log_2(21h^4) + 3 \le 10\ell + 14$ reduction steps,
$\le 20h^2$ list comparisons, $\le 8h^6$ values of $k$; in total $\le 8h^3\cdot c_0\cdot(10\ell + 14 + 20h^2 + 8h^6) \le 8h^3\cdot c_0\cdot 60h^6 = 480c_0h^9$
($\ell \le h$, so $10\ell + 14 \le 24h$, and $24h + 20h^2 + 8h^6 \le 60h^6$ for $h \ge 1$). Altogether $\le c_0(4h + 1 + 20h^2 + 8h^6 + 480h^9)
\le 520c_0h^9 = 5.2\cdot10^4h^9 < 2^{16}\cdot2^{9\ell} = 2^{9\ell+16}$ operations.

\emph{Turing-machine steps.} Each elementary operation on $\beta$-bit integers (an integer square root as $\beta$ iterations of
a $\beta$-bit multiplication and comparison) takes at most $\beta^4$ steps on a three-tape machine once its operands are under
the heads ($\beta \ge 8$; a generous bound for schoolbook arithmetic). Data movement: the procedure keeps a bounded number
of working integers plus the cycle list of $\le 20h^2$ entries (a form and a matrix mod $M'$, $\le 7\beta$ bits each), so bringing
an operand under a head costs at most the list's length, $\le 140h^2\beta \le 2^{2\ell+8}\cdot22\ell \le 2^{3\ell+13}$ steps ($\ell \le 2^\ell$). With
$\beta \le 22\ell$: $\beta^4 \le 22^4\ell^4 \le 2^{18}\cdot2^{4\ell}$, so one operation with its data movement costs $\le 2^{4\ell+18} + 2^{3\ell+13}
\le 2^{4\ell+19}$. Total $\le 2^{9\ell+16}\cdot2^{4\ell+19} = 2^{13\ell+35} \le 2^{20\ell+60}$.
\end{proof}

\nsection{4}{How Theorem B enters Theorem A (Part I D6, non-split case)}

The question that Part~I D6 asks in its non-split case, whether $N(u_0 + M_kU, v_0 + M_kV) = k$ has a solution $(U, V) \in \Z^2$, is the same as
$P(N, k, M_k, u_0, v_0)$ (substitute $u = u_0 + M_kU$, $v = v_0 + M_kV$). Parameters, with $\Pi = \Pi(s)$ from Lemma~2.8, $m = d_y \le \delta
\le \sqrt{2s}$, and the denominator form $B = c_1N^e$ of degree $m$ and height $\le e^{\Pi}$: $N$ primitive, so by Gelfond's lemma
$H(N) \le H(N^e) \le e^{m}H(B) \le e^{\delta+\Pi}$; $1 \le |k| \le R_1$ with $\log R_1 \le \rho_1 := 2\delta \log(2\delta) + 2\delta\Pi \le 3\delta\Pi$; $M_k = \lcm(|c_1k^e|,
|c_2k^{e'}|) \le |c_1c_2|R_1^{e+e'} \le e^{2\Pi}R_1^{\delta}$ ($e + e' \le \delta$ since $2e \le \deg B \le \delta$ and likewise $e'$). So
$h \le e^{2\Pi + 3\delta^2\Pi} \le e^{(6s+2)\Pi} \le e^{7s\Pi}$ and $\ell \le 1.45\cdot7s\Pi + 1 \le 11s\Pi(s)$ ($s \ge 3$). The number of calls is at most
$2R_1\cdot M_k^2 \le 2e^{3\delta\Pi}\cdot e^{4\Pi + 6\delta^2\Pi} \le e^{(12s + 3\sqrt{2s} + 5)\Pi} \le e^{20s\Pi} \le 2^{29s\Pi(s)}$. Hence the non-split case of D6
costs at most $2^{29s\Pi}\cdot2^{220s\Pi + 60} \le 2^{250 s \Pi(s)} \le 2^{3\cdot10^{17} s^{20}}$ Turing-machine steps for $s \ge 3$, with
$\Pi(s) \le 10^{15}s^{19}$ from Lemma~2.8. No constant is left unspecified. (The definite case $\Delta < 0$ is included.)

\npart{III}{Proofs of Lemmas B1, B3, B4, B5 of Part II}

The statements are in Part~II \S2 and the conventions in its \S1.
Nothing here uses Gauss's theorem (G) or any other outside result; Lagarias's (4.26) is re-proved (Fact~2).

\textbf{Conventions.} A form $[a, 2b, c]$ is $ax^2 + 2bxy + cy^2$ with $a, b, c \in \Z$, determinant $D = b^2 - ac$. Its
\emph{coefficients} are the three integers $a, b, c$ (so the middle coefficient is $b$, not $2b$); where a bound also holds
for $2b$ this is said. For $S \in \SL(2, \Z)$, $(Q\circ S)(x) := Q(Sx)$ for $x \in \Z^2$, so $(Q\circ S)\circ S' = Q\circ(SS')$. Matrices are
written row by row, $\m{p}{q}{r}{s}$. Throughout, $D > 0$ is not a square, hence $D \ge 2$ and $\sqrt D$ is irrational, $\sqrt D > 1$,
and $\sqrt D \le D$.

\section*{Facts used several times}

\begin{stmt}{Fact 1}[the step substitution]
For $Q = [a, 2b, c]$, $\lambda \in \Z$ and $S_\lambda := \m{0}{1}{-1}{\lambda}$:
$\det S_\lambda = 0\cdot\lambda - 1\cdot(-1) = 1$, and $Q\circ S_\lambda = [c, 2(-b - \lambda c), a + 2b\lambda + c\lambda^2]$; its determinant is $D$.
\end{stmt}
\begin{proof}
$S_\lambda(x, y)^\T = (y, -x + \lambda y)^\T$, so
\[
(Q\circ S_\lambda)(x, y) = a y^2 + 2b y(-x + \lambda y) + c(-x + \lambda y)^2 = c x^2 + 2(-b - \lambda c) xy + (a + 2b\lambda + c\lambda^2) y^2.
\]
Writing a form as $x^\T Ax$ with $A = \m{a}{b}{b}{c}$, $\det A = ac - b^2 = -D$, and $Q\circ S$ has matrix $S^\T AS$ with
$\det(S^\T AS) = (\det S)^2 \det A = -D$.
\end{proof}

So if $Q$ has determinant $D$ and $Q\circ S_\lambda = [c, 2b', c'']$, then $b'^2 - c c'' = D$, i.e.\ $c c'' = b'^2 - D$.

\begin{stmt}{Fact 2}[Lagarias (4.26)]
If $Q = [a, 2b, c]$ of determinant $D$ is reduced \textup{(}$0 < b < \sqrt D$ and
$\sqrt D - b < |a| < \sqrt D + b$\textup{)}, then $\sqrt D - b < |c| < \sqrt D + b$, $ac < 0$, and $|a|, |c|, 2b, b$ are all $< 2\sqrt D$.
\end{stmt}
\begin{proof}
$ac = b^2 - D < 0$ because $0 < b < \sqrt D$; so $|a||c| = D - b^2 = (\sqrt D - b)(\sqrt D + b)$, with both factors $> 0$.
From $|a| < \sqrt D + b$: $|c| = (\sqrt D - b)(\sqrt D + b)/|a| > \sqrt D - b$. From $|a| > \sqrt D - b$: $|c| < \sqrt D + b$. Finally
$|a|, |c| < \sqrt D + b < 2\sqrt D$ and $0 < b < 2b < 2\sqrt D$.
\end{proof}

\begin{stmt}{Fact 3}[representatives in a window]
Let $m \ge 1$ be an integer and let $J$ be an open interval of length $m$ whose
endpoints are irrational. Then every residue class mod $m$ has exactly one element in $J$. \textup{(}The integers $\equiv r \bmod m$
form a progression of step $m$; a half-open interval of length $m$ contains exactly one of them, and an open interval
of length $m$ with irrational, hence non-integer, endpoints contains the same integers as its half-open closure.\textup{)}
The intervals used below have endpoints of the form $q \pm \sqrt D$ with $q \in \Z$, which are irrational.
\end{stmt}

\section*{Lemma B1}

\emph{Statement.} As in \S2 of Part~II.

\textbf{$\boldsymbol{\alpha \ne 0}$.} If $\alpha = 0$ then $\Delta = \beta^2 - 4\cdot0\cdot\gamma = \beta^2$ is a square, contrary to the hypothesis of $P$. So $\alpha \ne 0$. (The
reducibility remark in the statement is the same fact: $N = v(\beta u + \gamma v)$.)

\textbf{The identity.} $4\alpha N(u, v) = 4\alpha^2u^2 + 4\alpha\beta uv + 4\alpha\gamma v^2 = (2\alpha u + \beta v)^2 - \beta^2v^2 + 4\alpha\gamma v^2 = (2\alpha u + \beta v)^2 - \Delta v^2$.

\textbf{$\boldsymbol{\Phi}$ is injective, and its image.} $\Phi(u, v) = (2\alpha u + \beta v, v)$. If $\Phi(u, v) = \Phi(u', v')$ then $v = v'$ and
$2\alpha u = 2\alpha u'$, so $u = u'$ since $\alpha \ne 0$. For $(X, Y) \in \Z^2$: $(X, Y) \in \Phi(\Z^2)$ iff $X - \beta Y \in 2\alpha\Z$, i.e.\ $X \equiv \beta Y \pmod{2|\alpha|}$,
and then the preimage is $((X - \beta Y)/(2\alpha), Y)$. Indeed, if $X - \beta Y = 2\alpha u$ with $u \in \Z$ then $\Phi(u, Y) = (X, Y)$;
conversely $X - \beta Y = 2\alpha u$ for $(X, Y) = \Phi(u, v)$.

\textbf{$\boldsymbol{C}$ is well defined and has $\boldsymbol{2|\alpha|}$ elements.} $M \mid M' = 2|\alpha|M$, so ``$\eta \equiv Y_0 \pmod M$'' depends only on $\eta \bmod M'$, and
``$\xi - \beta\eta \equiv X_0 - \beta Y_0 \pmod{M'}$'' is a congruence mod $M'$. The classes $\eta \in \Z/M'$ with $\eta \equiv Y_0 \pmod M$ are the
$M'/M = 2|\alpha|$ lifts of $Y_0 \bmod M$; for each, the second condition determines $\xi \in \Z/M'$ uniquely as $\xi = \beta\eta + X_0 - \beta Y_0$.
So $|C| = 2|\alpha|$.

\textbf{The congruence conditions correspond.} Let $(u, v) \in \Z^2$ and $(X, Y) = \Phi(u, v)$. Then $Y = v$, $Y_0 = v_0$, and
$X - \beta Y = 2\alpha u$, $X_0 - \beta Y_0 = 2\alpha u_0$. Hence
\begin{itemize}
\item $v \equiv v_0 \pmod M$ iff $Y \equiv Y_0 \pmod M$;
\item $u \equiv u_0 \pmod M$ iff $2\alpha(u - u_0) \in 2\alpha M \Z = M' \Z$ (multiplication by $2\alpha \ne 0$ is injective on $\Z$), iff
  $X - \beta Y \equiv X_0 - \beta Y_0 \pmod{M'}$.
\end{itemize}
So $(u, v) \equiv (u_0, v_0) \pmod M$ iff $(X \bmod M', Y \bmod M') \in C$.

Conversely, let $(X, Y) \in \Z^2$ with $(X \bmod M', Y \bmod M') \in C$. Then $X - \beta Y \equiv X_0 - \beta Y_0 = 2\alpha u_0 \equiv 0 \pmod{2|\alpha|}$,
because $2|\alpha|$ divides $M'$. So $(X, Y)$ lies in the image of $\Phi$; the point is not an extra hypothesis.

\textbf{The bijection.} Let $S_P$ be the set of $(u, v) \in \Z^2$ with $N(u, v) = k$ and $(u, v) \equiv (u_0, v_0) \pmod M$, and $S_R$ the
set of $(X, Y) \in \Z^2$ with $X^2 - \Delta Y^2 = K$ and $(X \bmod M', Y \bmod M') \in C$.
\begin{itemize}
\item $\Phi(S_P) \subset S_R$: for $(u, v) \in S_P$, $X^2 - \Delta Y^2 = 4\alpha N(u, v) = 4\alpha k = K$ by the identity, and the class is in $C$ by the
  correspondence of congruences.
\item $S_R \subset \Phi(S_P)$: for $(X, Y) \in S_R$, $(X, Y) = \Phi(u, v)$ with $(u, v) = ((X - \beta Y)/(2\alpha), Y) \in \Z^2$ (previous paragraph);
  $4\alpha N(u, v) = X^2 - \Delta Y^2 = K = 4\alpha k$, so $N(u, v) = k$ as $\alpha \ne 0$; and $(u, v) \equiv (u_0, v_0) \pmod M$ by the correspondence.
\item $\Phi$ is injective.
\end{itemize}
So $\Phi: S_P \to S_R$ is a bijection with inverse $(X, Y) \mapsto ((X - \beta Y)/(2\alpha), Y)$. In particular $S_P \ne \emptyset$ iff $S_R \ne \emptyset$,
which is the ``iff'' of the statement.\qed

\section*{Lemma B3}

\textbf{$\boldsymbol{c \ne 0}$.} If $c = 0$ then $D = b^2 - a\cdot0 = b^2$ is a square. So $c \ne 0$.

\textbf{$\boldsymbol\rho$ is well defined.} Since $\sqrt D$ is irrational, $|c| \ne \sqrt D$, so exactly one of the two cases applies.
\begin{itemize}
\item $|c| > \sqrt D$: the half-open interval $(-|c|/2, |c|/2]$ has length $|c|$, so it contains an integer $b' \equiv -b \pmod c$;
  then $|b'| \le |c|/2$. (If $|c|$ is even, $\pm|c|/2$ are both admissible; everything below holds for either choice. A
  procedure fixes $b' \in (-|c|/2, |c|/2]$.)
\item $|c| < \sqrt D$: by Fact~3 the open interval $(\sqrt D - |c|, \sqrt D)$ contains exactly one $b' \equiv -b \pmod c$.
\end{itemize}
In both cases $b + b' \equiv 0 \pmod c$, so $\lambda := -(b + b')/c \in \Z$, and $-b - \lambda c = -b + (b + b') = b'$. By Fact~1,
$Q\circ S_\lambda = [c, 2b', c'']$ with $c c'' = b'^2 - D$, so $c'' = (b'^2 - D)/c = c'$ and $c' \in \Z$. And $c' \ne 0$, because $b'^2 \ne D$
($D$ is not a square). The form $\rho(Q) = [c, 2b', c']$ again has determinant $D$, so $\rho$ can be iterated.

\textbf{(i)} Let $|c| \ge 2\sqrt{D/3}$, i.e.\ $c^2 \ge 4D/3$, i.e.\ $D \le (3/4)c^2$. Since $2/\sqrt3 > 1$, $|c| > \sqrt D$, so $b'^2 \le c^2/4$.
Both $b'^2$ and $D$ are $\ge 0$, so $|b'^2 - D| \le \max(b'^2, D) \le \max(c^2/4, 3c^2/4) = (3/4)c^2$. Hence
$|c'| = |b'^2 - D|/|c| \le (3/4)|c|$.

\textbf{(ii)} Let $\sqrt D < |c| < 2\sqrt{D/3}$. Then $b'^2 \le c^2/4 < D/3 < D$, so $|b'^2 - D| = D - b'^2 \le D$, and
$|c'| \le D/|c| < D/\sqrt D = \sqrt D$.

\textbf{(iii)} Let $|c| < \sqrt D$. Then $\sqrt D - |c| > 0$, so $0 < \sqrt D - |c| < b' < \sqrt D$. The form $\rho(Q) = [c, 2b', c']$ has first
coefficient $c$ and middle coefficient $b'$; reducedness requires $0 < b' < \sqrt D$ (just shown) and
$\sqrt D - b' < |c| < \sqrt D + b'$. The left inequality is $b' > \sqrt D - |c|$; the right one holds because $|c| < \sqrt D < \sqrt D + b'$.
So $\rho(Q)$ is reduced.

\textbf{The iteration.} Put $Q_0 := Q$, $Q_i := \rho(Q_{i-1})$, and write $Q_i = [c_{i-1}, 2b_i, c_i]$ for $i \ge 1$, with
$c_{-1} := a$, $b_0 := b$, $c_0 := c$; let $\lambda_i$ be the $\lambda$ used in the step $Q_{i-1} \to Q_i$, so
$\lambda_i = -(b_{i-1} + b_i)/c_{i-1}$ and $Q_i = Q_{i-1}\circ S_{\lambda_i}$. Every $c_i$ is a non-zero integer. Put $r := 2\sqrt{D/3}$;
since $D \ge 2$, $r \ge 2\sqrt{2/3} > 1$.

\emph{Contraction phase.} Let $t_0$ be the least $i \ge 0$ with $|c_i| < r$. It exists: as long as $|c_0|, \ldots, |c_{i-1}| \ge r$,
(i) gives $|c_i| \le (3/4)|c_{i-1}|$, hence by induction $|c_i| \le (3/4)^i |c|$, which is $< r$ for $i$ large.
If $t_0 \ge 1$, then $|c_0|, \ldots, |c_{t_0-1}| \ge r$, so $r \le |c_{t_0-1}| \le (3/4)^{t_0-1}|c|$, i.e.\ $(4/3)^{t_0-1} \le |c|/r$, so
$t_0 - 1 \le \log_{4/3}(|c|/r) = \log_2(|c|/r)/\log_2(4/3) \le \log_2|c|/\log_2(4/3)$, the last step because $r > 1$ and
$\log_2(|c|/r) \ge 0$. Now $1/\log_2(4/3) < 2.41$: this is $2.41\cdot\log_2(4/3) > 1$, i.e.\ $(4/3)^{241} > 2^{100}$, i.e.\
$2^{382} > 3^{241}$, which holds (exact integer comparison, \verb|python3 -c 'print(2**382 > 3**241)'| prints \texttt{True}; for a
control that must fail, $2^{381} > 3^{241}$ prints \texttt{False}, so the comparison is sharp in the exponent of $2$). As $\log_2|c| \ge 0$, $t_0 \le 1 + 2.41\cdot\log_2|c|$. If $t_0 = 0$ this bound holds trivially.

\emph{Finishing.} $|c_{t_0}| < r$, and $|c_{t_0}| \ne \sqrt D$. If $|c_{t_0}| < \sqrt D$, then $Q_{t_0+1}$ is reduced by (iii). If
$\sqrt D < |c_{t_0}| < r$, then $|c_{t_0+1}| < \sqrt D$ by (ii), and $Q_{t_0+2}$ is reduced by (iii). So some $Q_t$ with
$t \le t_0 + 2 \le 2.41\cdot\log_2 \max(1, |c|) + 3$ is reduced. The first reduced iterate $\rho^*(Q) = Q_{t^*}$ has $t^* \le t$ ($t^* = 0$
if $Q$ is itself reduced, with $S_Q$ the identity matrix).

\textbf{Coefficient bound.} Let $W := \max(|a|, |b|, |c|, D)$. Claim: for $0 \le i \le t$, $|c_i| \le \max(|c|, D) \le W$ and
$|b_i| \le W$; with $c_{i-1}$ (also $\le W$, by the claim for $i - 1$, or $= a$ for $i = 0$) these are the coefficients of $Q_i$.
Induction on $i$; $i = 0$ is the definition of $W$. Step $i - 1 \to i$ ($1 \le i \le t$), by the case of $|c_{i-1}|$:
\begin{itemize}
\item $|c_{i-1}| \ge r$: $|c_i| \le (3/4)|c_{i-1}| \le \max(|c|, D)$ by (i); $|b_i| \le |c_{i-1}|/2 \le W$.
\item $\sqrt D < |c_{i-1}| < r$: $|c_i| < \sqrt D \le D$ by (ii); $|b_i| \le |c_{i-1}|/2 \le W$.
\item $|c_{i-1}| < \sqrt D$: $0 < b_i < \sqrt D \le D \le W$, and $|c_i| = (D - b_i^2)/|c_{i-1}| \le D - b_i^2 < D$.
\end{itemize}
(In the bracket $[a, 2b, c]$ the displayed middle entry $2b_i$ is then $\le 2W$ in absolute value; the statement's
``coefficients'' are $a, b, c$, as fixed in the conventions.)

\textbf{Bound on $\boldsymbol\lambda$.} $|\lambda_i| \le |b_{i-1}|/|c_{i-1}| + |b_i|/|c_{i-1}|$. The first term is $\le |b_{i-1}| \le W$ since
$|c_{i-1}| \ge 1$. The second is $\le 1/2$ if $|c_{i-1}| > \sqrt D$ (then $|b_i| \le |c_{i-1}|/2$), and $< \sqrt D$ if $|c_{i-1}| < \sqrt D$
(then $0 < b_i < \sqrt D$ and $|c_{i-1}| \ge 1$). As $\sqrt D > 1$, $|\lambda_i| \le W + \sqrt D$, within the stated $W + \sqrt D + 1$.

\textbf{Inverse.} $\m{0}{1}{-1}{\lambda}\m{\lambda}{-1}{1}{0} = \begin{psmallmatrix}0\cdot\lambda + 1\cdot1 & 0\cdot(-1) + 1\cdot0\\ -\lambda + \lambda & 1 + 0\end{psmallmatrix} = \m{1}{0}{0}{1}$, so
$S_\lambda^{-1} = \m{\lambda}{-1}{1}{0}$.

\textbf{$\boldsymbol{\rho^*(Q) = Q\circ S_Q}$.} By induction $Q_i = Q\circ(S_{\lambda_1}\cdots S_{\lambda_i})$, using $Q_i = Q_{i-1}\circ S_{\lambda_i}$ and
$(Q\circ S)\circ S' = Q\circ(SS')$.\qed

\section*{Lemma B4}

Let $Q_1 = [a_1, 2b_1, c_1]$ be reduced of determinant $D$. By Fact~2, $\sqrt D - b_1 < |c_1| < \sqrt D + b_1$ and $c_1 \ne 0$.

\textbf{The $\boldsymbol\lambda$ of (5.2) exists and is unique.} The open interval $J := (-\sqrt D - b_1, -\sqrt D - b_1 + |c_1|)$ has length $|c_1|$ and
irrational endpoints; the multiples of $c_1$ are the class $0 \bmod |c_1|$, so by Fact~3 exactly one $\lambda c_1$ ($\lambda \in \Z$) lies in
$J$. Put $b_2 := -b_1 - \lambda c_1$. Subtracting the inequalities of $J$ from $-b_1$ gives $\sqrt D - |c_1| < b_2 < \sqrt D$. By Fact~1,
$Q_2 := Q_1\circ S_\lambda = [c_1, 2b_2, c_2]$ with $c_1c_2 = b_2^2 - D$, so $c_2 = (b_2^2 - D)/c_1 \in \Z$.

\textbf{(i) $\boldsymbol{Q_2}$ is reduced.} We need $0 < b_2 < \sqrt D$ and $\sqrt D - b_2 < |c_1| < \sqrt D + b_2$. Already $b_2 < \sqrt D$ and
$b_2 > \sqrt D - |c_1|$ (the latter is $\sqrt D - b_2 < |c_1|$). Remaining: $b_2 > 0$ and $|c_1| < \sqrt D + b_2$. Since $|c_1| \ne \sqrt D$:
\begin{itemize}
\item $|c_1| < \sqrt D$: $b_2 > \sqrt D - |c_1| > 0$, and $|c_1| < \sqrt D < \sqrt D + b_2$.
\item $|c_1| > \sqrt D$: the integer $|c_1| - b_1$ is $\equiv -b_1 \pmod{c_1}$, and lies in $(\sqrt D - |c_1|, \sqrt D)$: it is $< \sqrt D$ because
  $|c_1| < \sqrt D + b_1$ (Fact~2), and it is $> 0 > \sqrt D - |c_1|$ because $|c_1| > \sqrt D > b_1$. By Fact~3 (uniqueness in the
  window of length $|c_1|$) $b_2 = |c_1| - b_1$. Then $b_2 > 0$ (just shown), and $|c_1| < \sqrt D + b_2 = \sqrt D + |c_1| - b_1$ is
  $b_1 < \sqrt D$, which holds.
\end{itemize}
So the right neighbour of a reduced form is reduced.

\emph{Bound on $\lambda$.} The right endpoint of $J$ is $|c_1| - \sqrt D - b_1 < 0$ by Fact~2. So $-(\sqrt D + b_1) < \lambda c_1 < 0$: hence $\lambda \ne 0$,
i.e.\ $|\lambda| \ge 1$, and $|\lambda| \le |\lambda||c_1| < \sqrt D + b_1 < 2\sqrt D$. This is stronger than the stated $|\lambda| < 2\sqrt D + 1$.

\emph{$\It$ is reduced.} $\It = [1, 2\lambda_0, \mu]$ with $\lambda_0 := \lfloor\sqrt D\rfloor$, $\mu := \lambda_0^2 - D$; its determinant is $\lambda_0^2 - 1\cdot\mu = D$. As $D \ge 2$,
$\lambda_0 \ge 1$, and $\lambda_0 < \sqrt D$ since $\sqrt D \notin \Z$; so $0 < \lambda_0 < \sqrt D$. Also $\sqrt D - \lambda_0 < 1$ (definition of floor) and
$1 < \sqrt D < \sqrt D + \lambda_0$. So $\It$ is reduced. (Also $I\circ S^* = \It$: $(x + \lambda_0y)^2 - Dy^2 = x^2 + 2\lambda_0xy + (\lambda_0^2 - D)y^2$.)
By induction on $j$, every $Q^{(j)}$ is reduced, and every $S^{(j)}$ is an $S_\lambda$ with $1 \le |\lambda| < 2\sqrt D$.

\textbf{(ii) At most $\boldsymbol{4D}$ reduced forms; the cycle closes.} Let $\R$ be the set of reduced forms of determinant $D$. For
$[a, 2b, c] \in \R$: $b \in \{1, \ldots, \lambda_0\}$ ($0 < b < \sqrt D$); $|a|$ is an integer in the open interval $(\sqrt D - b, \sqrt D + b)$ of length $2b$
with irrational endpoints, so there are exactly $2b$ choices for $|a|$ (all positive, since $\sqrt D - b > 0$) and $4b$ for $a$;
and $c = (b^2 - D)/a$ is determined by $(a, b)$. Hence
\[
|\R| \le \sum_{b=1}^{\lambda_0} 4b = 2\lambda_0(\lambda_0 + 1) = 2\lambda_0^2 + 2\lambda_0 < 2D + 2\sqrt D \le 4D,
\]
using $\lambda_0 < \sqrt D$ and $\sqrt D \le D$.

Let $R\colon \R \to \R$ be the right-neighbour map (well defined by (i)). \emph{$R$ is injective:} if $R(Q_1) = Q_2 = [c_1, 2b_2, c_2]$
with $Q_1 = [a_1, 2b_1, c_1] \in \R$, then $c_1$ is the first coefficient of $Q_2$; $b_1 \equiv -b_2 \pmod{c_1}$ since $b_2 = -b_1 - \lambda c_1$;
and $b_1 \in (\sqrt D - |c_1|, \sqrt D)$ because $b_1 < \sqrt D$ and $\sqrt D - b_1 < |c_1|$ (Fact~2). By Fact~3, $b_1$ is the unique element of
the class of $-b_2 \bmod |c_1|$ in that window, so $b_1$ is a function of $Q_2$; and $a_1 = (b_1^2 - D)/c_1$. So $Q_1$ is determined by
$Q_2$. (This proves the existence of a unique reduced left neighbour; nothing from Lagarias \S5.1 is needed.)

An injective map of a finite set to itself is a bijection. With $n := |\R|$, among $\It, R(\It), \ldots, R^n(\It)$ ($n + 1$ elements
of $\R$) two coincide: $R^i(\It) = R^{i'}(\It)$ with $0 \le i < i' \le n$. Applying $R^{-i}$ gives $R^{i'-i}(\It) = \It$ with
$1 \le i' - i \le n$. So the least $k \ge 1$ with $Q^{(k)} = \It$ exists and is $\le n < 4D$; this $k$ is $2p$, so $2p \le 4D$ (indeed
$2p < 4D$).

\emph{Remark ($k$ is even, so the notation $2p$ is consistent).} If $Q_2 = R(Q_1)$, the first coefficient of $Q_2$ is $c_1$, whose
sign is opposite to that of $a_1$ ($a_1c_1 < 0$, Fact~2). So the sign of the first coefficient of $Q^{(j)}$ is $(-1)^j$
($\It$ has first coefficient $1 > 0$), and $Q^{(k)} = \It$ forces $k$ even.

\textbf{(iii) $\boldsymbol{Q^{(1)}, \ldots, Q^{(2p)}}$ are pairwise distinct.} If $Q^{(i)} = Q^{(i')}$ with $1 \le i < i' \le 2p$, then applying
the inverse of the bijection $R$ $i$ times gives $\It = Q^{(0)} = Q^{(i'-i)}$ with $1 \le i' - i < 2p$, contradicting the
minimality of $2p$.

\textbf{(iv) Coefficient bound.} Every $Q^{(j)}$ is reduced by (i), so by Fact~2 its coefficients $a, b, c$ satisfy
$|a|, |c| < 2\sqrt D$ and $0 < b < \sqrt D$; also the middle entry $2b$ is $< 2\sqrt D$.\qed

\section*{Lemma B5}

Write $n := M' \ge 1$ and $R_n := \Z/n$. $\SL(2, R_n)$ is the set of $\m{a}{b}{c}{d}$ with $a, b, c, d \in R_n$ and $ad - bc = 1$.

\textbf{$\boldsymbol{|\SL(2, R_n)| \le n^3}$.} Fix the first column $(a, c) \in R_n^2$ ($n^2$ choices). The map $\varphi\colon R_n^2 \to R_n$,
$\varphi(b, d) := ad - bc$, is a homomorphism of additive groups ($\varphi(b + b', d + d') = \varphi(b, d) + \varphi(b', d')$). The matrices
with first column $(a, c)$ in $\SL(2, R_n)$ correspond to $\varphi^{-1}(1)$. If $\varphi^{-1}(1)$ is non-empty it is a coset of $\ker \varphi$,
and $1 \in \operatorname{im} \varphi$; $\operatorname{im} \varphi$ is a subgroup of $R_n$ containing $1$, so $\operatorname{im} \varphi = R_n$, and $|\ker \varphi| = |R_n^2|/|\operatorname{im} \varphi| = n^2/n = n$.
So $|\varphi^{-1}(1)| \le n$ in all cases, and $|\SL(2, R_n)| \le n^2 \cdot n = n^3$. (For $n = 1$, $R_1 = \{0\}$ with $1 = 0$, and
$\SL(2, R_1)$ has exactly one element; the bound reads $1 \le 1$.)

\textbf{The order of $\boldsymbol{\bar U}$.} $U \in \SL(2, \Z)$, and entrywise reduction mod $n$ is a ring homomorphism $\Z \to R_n$, hence a group
homomorphism $\SL(2, \Z) \to \SL(2, R_n)$ (it respects products and the determinant). So $\bar U \in G := \SL(2, R_n)$, a finite
group with $|G| \le n^3$. Among $\bar U^0, \bar U^1, \ldots, \bar U^{|G|}$ ($|G| + 1$ elements of $G$) two coincide, $\bar U^i = \bar U^{i'}$ with
$0 \le i < i' \le |G|$; multiplying by $\bar U^{-i}$ gives $\bar U^{i'-i} = 1$ with $1 \le i' - i \le |G|$. Let $\omega$ be the least $\omega \ge 1$ with
$\bar U^\omega = 1$; then $\omega \le |G| \le n^3 = M'^3$ (by Lagrange $\omega$ even divides $|G|$, not needed).

\textbf{$\boldsymbol{\{\bar U^k : k \in \Z\} = \{\bar U^k : 0 \le k < \omega\}}$.} ``$\supseteq$'' is trivial. For $k \in \Z$ write $k = q\omega + s$ with $q \in \Z$, $0 \le s < \omega$
(division with remainder); then $\bar U^k = (\bar U^\omega)^q \bar U^s = 1^q \bar U^s = \bar U^s$, valid also for $q < 0$ since
$(\bar U^\omega)^{-1} = 1$.\qed

\npart{IV}{Explicit running time of algorithm D}

This part proves that Theorem~A's bound $2^{s^{2^{420}+1}}$ holds for every input of size $s \ge 3$ with no unspecified constant (the steps are those of Part~I \S3 and Part~II \S3--\S4). Result: every step other than D4 costs at most $2^{P(s)}$ with $\boldsymbol{P(s) = 10^{18} s^{20}}$ (the count gives
$2.7\cdot10^{17} s^{20}$), and $P(s) + 1 \le s^{2^{420}}$ for all $s \ge 3$ (\S9). D4 summed over the factors costs at most
$2^{\Ef(s)}$ with $\Ef(s) = 6.6s^2(2s)^{2^{419}}$ and $\log_2 \Ef \le 2^{420} \log_2 s - 1$ (\S3a). The scalar
inequalities are checked by \code{checks/running-time-explicit-check.py} (\S11).

\nsection{0}{Model, facts, search bounds}

\textbf{0.1 Model.} A three-tape Turing machine. An \emph{elementary operation} is $+$, $-$, $\times$, division with remainder,
comparison, copy, integer square root, or a counter increment, on integers stored on the work tapes. Convention:
if during a step all data on the work tapes occupy at most $\beta$ bits ($\beta \ge 8$), one elementary operation, including
bringing its operands under the heads, costs at most $\beta^4$ machine steps (schoolbook arithmetic is $O(b^2)$ for $b$-bit
operands, data movement $O(\beta)$). This is the convention of Part~II \S3 with $\beta$ taken as the whole
working storage, which also pays for data movement. So the time of a step is at most (number of elementary
operations)$\cdot\beta^4$. From D2 on, the tapes also hold what D1 leaves ($f$ and the factor list, $\le 123s^3$ bits, \S1);
every storage bound below includes it (in \S4--\S8 it is absorbed, being $< 10^{-15}$ of the stated $\beta$). Polynomials are dense coefficient arrays; a product of polynomials with $a$ and $b$ coefficients takes
$ab$ multiplications and $ab$ additions (schoolbook). A determinant of order $r$ is evaluated by the Leibniz expansion:
enumerate all $r^r$ maps $\{1, \ldots, r\} \to \{1, \ldots, r\}$ (odometer), discard non-injective ones ($\le r^2$ comparisons), sign by
counting inversions ($\le r^2$), multiply the $r$ entries, add: $\le 2r^2 + 2r + 1$ operations per map.

\textbf{0.2 Facts for real $\boldsymbol{s \ge 3}$.} $s = \sum_\alpha \max(\log|a_\alpha|, 1)$ over the monomials of degree $\le d$; $d \le \sqrt{2s}$ (each of the
$(d+1)(d+2)/2$ monomials adds $\ge 1$), so the number of coefficient slots of degree $\le d$ is $\le s$; $H(f) := \max|a_\alpha| \le e^s$.
For a factor $f_i$: $\delta \le d$, $H(f_i) = e^{H_i}$ with $H_i \le s + 2d \le 3s$ (Gelfond).
\begin{itemize}
\item F1. $\sqrt{2s} \le 0.8165 s$; $\delta + 1 \le 1.15 s$; $(\delta + 1)^2 \le 4s$; $\delta^2 \le 2s$; $\delta^2 + 1 \le (7/3)s$; $2\delta^2 + 1 \le (13/3)s$.
  (Each ratio is largest at $s = 3$.)
\item F2. $\log_2 s \le 0.53 s$ and $\sqrt s \le s/\sqrt3$ ($\log_2 s / s$ is decreasing for $s \ge e$).
\item F3. For a determinant of order $r \le 2\delta$: $r^r \le 2^{4s}$ (with $t = 2\sqrt{2s} \ge 4$: $t \log_2 t \le t^2/2 = 4s$), and the Leibniz
  cost per map is $\le 2r^2 + 2r + 1 \le 16s + 3.3s + 1 \le 20s$.
\item F4. $p_1 := 2\delta(\log 2\delta + \log(\delta+1) + \log \delta + H_i) \le 13.7 s^{3/2} \le 20 s^{3/2}$ (Lemma~2.3; $\log t \le t/e$ gives the
  logarithms $\le 3\cdot2\delta/e$, so $p_1 \le 12\delta^2/e + 6\delta s \le 8.83s + 8.49 s^{3/2}$).
\item F5. With $\delta = \sqrt{2s}$, $H = 3s$ in Lemma~2.8's formula ($\Pi$ is increasing in $\delta$ and $H_i$):
  $L_0 \le 3\cdot10^7(2s)^{15.5}\cdot8.62s$ (the bracket $\log 9 + (5\delta+4)\log \delta + 3s \le 8.62s$, using $\tfrac12\log 2s \le \sqrt{2s}/e$),
  $L_1 \le 3.4\cdot10^{13} s^{18}$, $L_2 \le 1.93\cdot10^{14} s^{18.5}$, $\Pi \le 2.06\cdot10^{14} s^{18.5} \le 1.19\cdot10^{14} s^{19}$. So the bound
  $\Pi \le 10^{15} s^{19}$ of Lemma~2.8 holds with a factor $8$ to spare.
\item F6. If $\delta \ge 2$: $\Pi \ge L_2 = 4\delta L_1 \ge 8\delta^2sL_0 \ge 32sL_0$ and $L_0 \ge 3\cdot10^7\cdot2^{31}(\log 9 + 14 \log 2) \ge 7.6\cdot10^{17}$, so
  $\Pi \ge 2.4\cdot10^{19} s \ge 10^{19} s$.
\end{itemize}

\textbf{0.3 Computable search bounds.} The bounds $e^{2d+s}$ (D1), $e^{H_i}$ (D2), $e^{p_1}$ (D3), $e^{\Pi(s)}$ (D5) of
Part~I are not integers, and $s$, $H_i$ and $\Pi$ involve logarithms; the algorithm uses integer bounds
that dominate them:
\begin{itemize}
\item D1: $X_1 := 8^d\cdot H(f) \ge e^{2d}H(f)$ (Gelfond's bound for a divisor of $f$, see \S1).
\item D2: $1 + H(f_i)$ (Cauchy). D3: $1 + H(R_1)$ and $1 + H(f_i(a, \cdot))$ (Cauchy; the leading coefficient is a nonzero
  integer), with $H(R_1) \le e^{p_1}$ by Lemma~2.3.
\item D5: for an integer $t \ge 1$ let $\lambda(t) := 0.69315\cdot\bitlen(t^{1000})/1000$, where $\bitlen(n) = \lfloor\log_2 n\rfloor + 1$. Then
  $\log t \le \lambda(t) \le 1.000005 \log t + 0.0007$. Let $s^+ := \sum_\alpha \max(\lambda(|a_\alpha|), 1)$ (so $s \le s^+ \le 1.0008 s$) and $\Pi^+$ the value
  of Lemma~2.8's formula with every logarithm $\log t$ replaced by $\lambda(\lceil t\rceil)$, $H_i$ by $\lambda(H(f_i))$ and $s$ by $s^+$, computed
  in rationals; $\Pi \le \Pi^+$. The box is $|\text{coefficient}| \le X := 2^{\lceil 1.4427\Pi^+\rceil}$, and $\Pih := \log X = \lceil 1.4427\Pi^+\rceil \log 2$. So
  $e^{\Pi} \le X$, i.e.\ $\Pi \le \Pih$, and $\Pih \le 1.0003\Pi^+ + 0.7 \le 10^{15} s^{19}$ (checked in \S11 with the substitutions above;
  the factor-8 margin of F5 absorbs them). Everything below is stated with $\Pih$, the bound actually searched.
  F6 gives $\Pih \ge 10^{19} s$ when $\delta \ge 2$.
\end{itemize}

\textbf{0.4 Absorption.} For $\delta \ge 2$ every exponent below has the form (main term)$\cdot\Pih$ + (lower terms), the lower terms
being at most linear in $s$ plus multiples of $\log_2 s$ and $\log_2 \Pih \le 50 + 19 \log_2 s$. Since $\Pih \ge 10^{19} s$, each absorption
below costs less than $10^{-15}$ of the main term; the check script tests each such inequality at $\Pih = 10^{19} s$,
where its slack is least (the slack is increasing in $\Pih$).

\nsection{1}{D0 and set-up; D1 (factor by search)}

\textbf{D0, set-up.} Test $f = 0$ or constant; compute $d$, $H(f)$, content, and $s^+$ ($\le s$ numbers $t$, each needing $t^{1000}$,
$\le 1443s + 1000$ bits). Operations $\le 1010s$, $\beta \le 1443s + 1000 + 20s^2 \le 700s^2$. Time $\le 1010s\cdot(700s^2)^4 \le \boldsymbol{2^{21s}}$.

\textbf{D1.} Candidates: $g \in \Z[x, y]$ with $\deg g \le d$, every coefficient in $[-X_1, X_1]$: at most $(2X_1+1)^s \le (3X_1)^s$
candidates, $\log_2 N_1 \le s(1.585 + 3\sqrt{2s} + 1.4427s)$. If $g \mid f$ in $\Z[x, y]$ then, by Gelfond with
$\deg_x f + \deg_y f \le 2d$, $H(g) \le H(g)H(f/g) \le e^{2d}H(f) \le X_1$; so every divisor of $f$ is a candidate.
Procedure: $h := f/\mathrm{content}(f)$. Round: scan all candidates, test $g \mid h$ (below), keep the dividing $g$ of least total
degree $\ge 1$; $f_i :=$ its primitive part, sign-normalised; divide $h$ by $f_i$ as often as it goes; repeat while $\deg h \ge 1$.
The chosen $f_i$ is irreducible in $\Q[x, y]$ (a factorisation into non-constant factors gives, by Gauss, a primitive
integer divisor of $h$, hence of $f$, of smaller degree, which is a candidate). Rounds $\le d \le s$.
Divisibility test $g \mid h$ in $\Z[x, y]$: lexicographic exact division: take the leading term $c x^a y^b$ of the remainder $r$
(start $r = h$) and $c' x^{a'} y^{b'}$ of $g$; fail unless $a \ge a'$, $b \ge b'$, $c' \mid c$, $|c/c'| \le X_1$, and the degree-box test
$a - a' + \deg_x g \le d$ and $b - b' + \deg_y g \le d$ holds; subtract $(c/c') x^{a-a'} y^{b-b'} g$; succeed at $r = 0$; fail
after $(d+1)^2$ iterations. The box test keeps $r$ inside the $(d+1)^2$ dense array. If $g \mid h$, the quotient $q$ divides $f$, so
$|\text{coeff } q| \le X_1$; every term of $q$ also satisfies the box test ($\deg_x q + \deg_x g = \deg_x h \le d$, likewise in $y$); and
the division produces $q$'s terms in decreasing order, at most $(d+1)^2 \le 4s$ of them.
Remainder coefficients are $\le X_1 + (d+1)^2X_1^2$ ($H(h) \le X_1$), of $\le 2 + \log_2 4s + 2(1.4427s + 3\sqrt{2s}) \le 11s$ bits.
Operations: per iteration $\le 4s$ (leading term) $+ 9$ (tests) $+ 2s$ (subtract) $\le 9s$; per test $\le 4s\cdot9s + 4s \le 38s^2$; per
candidate, with odometer and degree comparison, $\le 40s^2$. Per round the post-processing ($\le d$ divisions, $\le s$ gcds of
$\le 11s$-bit numbers) is $\le 49s^3$. Total $\le s(40s^2N_1 + 49s^3) \le 89s^4N_1$.
Storage: $\le d(d+1)^2 \le 3.3s^2$ coefficients of found factors, $f$, $h$, $q$, $r$ ($\le 16s$), $g$ and the best $g$ so far ($\le 2s$),
counters: $\le 11.2s^2$ numbers of $\le 11s$ bits, $\beta \le 123s^3$.
Time $\le 2^{s(1.585 + 3\sqrt{2s} + 1.4427s)}\cdot89s^4\cdot(123s^3)^4 \le \boldsymbol{2^{12s^2}}$.

\nsection{2}{D2 (univariate factor), per factor}

$f_i \in \Z[x]$ (or $\Z[y]$), degree $\delta$: test every $a$ with $|a| \le 1 + H(f_i)$: $\le 5e^{3s} = 2^{2.322 + 4.3281s}$ values.
Per $a$: Horner, zero test, increment $\le 2\delta + 3 \le 3s$ operations. $|f_i(a)| \le (\delta+1)e^{3s}(2e^{3s})^\delta$, $\le 6s^2$ bits;
storage $\le 15s^2$ bits for this step plus $\le 123s^3$ bits left by D1, $\beta \le 128s^3$.
Time $\le 2^{2.322+4.3281s}\cdot3s\cdot(128s^3)^4 \le 2^{32 + 4.3281s + 13 \log_2 s} \le \boldsymbol{2^{22s}}$.

\nsection{3}{D3 (singular integer points), per factor}

Phase~1, $R_1 = \Res_y(f_i, \partial_x f_i)$ by Leibniz on the Sylvester matrix of order $r \le 2d_y \le 2\delta$ with entries in $\Z[x]$ of
degree $\le d_x$: $\le 2^{4s}$ maps (F3); per map $r$ successive products of a polynomial of degree $\le 2\delta^2$ with one of degree
$\le \delta$, $\le 2\delta\cdot2(2\delta^2+1)(\delta+1) \le 70s^2$ operations, plus $\le 8s$: $\le 78s^2$ operations. All coefficients, partial sums included,
are $\le (2\delta)!(\delta+1)^{2\delta}(\delta e^{H_i})^{2\delta} \le 2^{4s}e^{p_1}$: $\le 1.4427p_1 + 4s \le 31.2s^{3/2}$ bits.
Phase~2, every $a$ with $|a| \le 1 + H(R_1) \le 1 + e^{p_1}$: $\le 2^{2.33 + 28.9s^{3/2}}$ values, Horner on $\deg R_1 \le 2\delta^2 \le 4s$:
$\le 9s$ operations; $|R_1(a)|$ has $\le 127s^{5/2}$ bits.
Phase~3, for each of the $\le 2\delta^2 \le 4s$ integer roots $a$ of $R_1$ ($R_1 \ne 0$ by Lemma~2.3): form $g_a := f_i(a, \cdot)$ ($\le 8s$
operations), $\log H(g_a) \le G := \log(\delta+1) + 3s + \delta(p_1 + \log 2) \le 29.7s^2$; test every $b$ with $|b| \le 1 + H(g_a)$:
$\le 5e^G = 2^{2.33 + 1.4427G}$ values, $\le 3s$ operations each (Horner); $|f_i(a, b)|$ has $\le 50s^3$ bits.
Operations $\le 2^{4s}\cdot78s^2 + 2^{2.33+28.9s^{3/2}}\cdot9s + 4s(8s + 2^{2.33+1.4427G}\cdot3s)$. Storage: Sylvester matrix and
products $\le 14.2s^2$ numbers of $\le 31.2s^{3/2}$ bits, phases 2--3 $\le 270s^3$ bits, D1's data $\le 123s^3$ bits: $\beta \le 700s^{7/2}$.
Time $\le \boldsymbol{2^{51s^2}}$.

\nsection{3a}{D4 (Siegel search), per factor}

Run only for $\delta \ge 2$ (and, after D2, $d_x, d_y \ge 1$).
\begin{itemize}
\item \textbf{Integer box.} $\Bh_i := \delta^{2^{420}}\cdot(\lceil\log_2(1 + H(f_i))\rceil + 2)$, computed exactly: $\lceil\log_2(1 + H)\rceil$ is the bit length
  of $H$ ($H \ge 1$), $\delta^{2^{420}}$ takes 420 squarings. The search is $|a| \le 2^{\Bh_i}$. This dominates $e^{B_i}$: $\log_2 e^{B_i} =
  \delta^{2^{420}}\cdot\log_2e\cdot(H_i + 1) \le \delta^{2^{420}}(\log_2 H(f_i) + 2) \le \Bh_i$, since $\log_2e\cdot H_i = \log_2 H(f_i)$ and $\log_2 e \le 2$. (With
  ``$+1$'' in place of ``$+2$'' this fails: it would need $\log_2 e \le 1$.)
  Upper bound: $\lceil\log_2(1 + H(f_i))\rceil \le \log_2(1 + e^{3s}) + 1 \le 4.3281s + 1.01$ and $\delta \le \sqrt{2s}$, so
  $\Bh_i \le \bar B(s) := (2s)^{2^{419}}(4.33s + 3.02) \le 5.34s\cdot(2s)^{2^{419}}$; and $\Bh_i \ge 2^{2^{420}}$.
\item \textbf{Candidates $\boldsymbol a$:} $\le 2^{\Bh_i+1} + 1 \le 2^{\Bh_i+2}$.
\item \textbf{Roots, per $\boldsymbol a$.} $g_a := f_i(a, \cdot) \in \Z[y]$ is nonzero ($x - a \nmid f_i$, $f_i$ irreducible with $d_y \ge 1$). Its coefficients
  (Horner in $x$, $\le 2(\delta+1)^2 \le 8s$ operations) are $\le (\delta+1)H(f_i)2^{\delta\Bh_i}$, so $\log_2 H(g_a) \le \delta\Bh_i + \log_2(\delta+1) + 4.3281s
  \le \delta\Bh_i + 5s$. Integer roots by Cauchy enumeration, as in D3: every $b$ with $|b| \le 1 + H(g_a)$, $\le 2^{\delta\Bh_i+5s+2}$
  values, Horner, zero test and increment $\le 2\delta + 3 \le 3s$ operations each. Per $a$ $\le 8s + 2^{\delta\Bh_i+5s+2}\cdot3s
  \le 2^{\delta\Bh_i+5s+4}s$ operations.
\item \textbf{Bits.} $a$: $\le \Bh_i + 1$; coefficients of $g_a$ and $b$: $\le \delta\Bh_i + 5s + 2$; $|g_a(b)| \le (\delta+1)H(g_a)(1 + H(g_a))^\delta$:
  $\le (\delta+1)(\delta\Bh_i + 5s + 2)$. With $f_i$ and D1's data ($\le 150s^3$ bits): $\beta \le (2\delta+4)(\delta\Bh_i + 5s + 2) + 150s^3
  \le (2\delta^2 + 4\delta + 1)\Bh_i \le 8s\Bh_i$ ($\Bh_i \ge 2^{2^{420}}$ absorbs the rest; $2\delta^2 + 4\delta + 1 \le 4s + 3.27s + 0.34s$).
\item \textbf{Per factor.} Time $\le 2^{\Bh_i+2}\cdot2^{\delta\Bh_i+5s+4}s\cdot(8s\Bh_i)^4 + 420\cdot(8s\Bh_i)^4$ (computing $\Bh_i$), so
  $\log_2 \le (\delta+1)\Bh_i + 4\log_2 \Bh_i + 5s + 19 + 5\log_2 s \le 1.15s\cdot\bar B + 0.05s\cdot\bar B$ ($\log_2 \bar B \le 2^{419} \log_2 2s + \log_2 5.34s$ is
  negligible against $\bar B \ge 2^{2^{420}}$). Hence the exponent per factor is at most
  $\boldsymbol{E_4(s) := 1.2s\cdot\bar B(s) \le 6.5s^2(2s)^{2^{419}}}$.
\item \textbf{Summed over the $\boldsymbol{\le 0.8165s}$ factors:} $\le 0.8165s\cdot2^{E_4} \le 2^{\Ef}$ with
  $\boldsymbol{\Ef(s) := E_4(s) + \log_2 s \le 6.6s^2(2s)^{2^{419}}}$.
\item \textbf{Check.} $\log_2 \Ef \le 2^{420} \log_2 s - 1$ for all $s \ge 3$. Proof: with $x := \log_2 s \ge \log_2 3 > 1.58$,
  $\log_2 \Ef \le \log_2 6.6 + 2x + 2^{419}(1 + x)$, so it suffices that $2^{419}(x - 1) \ge 2x + \log_2 6.6 + 1$ (the margin is
  $2^{419}(\log_2 s - 1)$). The difference is increasing in $x$ (derivative $2^{419} - 2 > 0$), and at $x = \log_2 3$ the left side is
  $\ge 0.58\cdot2^{419}$ while the right side is $\le 7$. $\square$ Hence $\Ef \le s^{2^{420}}/2$, and D4 over all factors costs
  $\le 2^{s^{2^{420}}/2}$. The script verifies the inequality at $s = 3$ in exact arithmetic (\S11).
\end{itemize}

\nsection{4}{D5 (parametrisation search), per factor}

\textbf{$\boldsymbol{\delta = 1}$.} $\gcd(\alpha, \beta) \mid \gamma$: Euclid on $\le 4.33s + 2$-bit numbers, $\le 22s$ operations, $\beta \le 25s + 123s^3 \le 126s^3$:
time $\le 22s\cdot(126s^3)^4 \le \boldsymbol{2^{20s}}$.

\textbf{$\boldsymbol{\delta \ge 2}$.} Set-up: $\Pi^+$ and $X$ (\S0.3): $\le 7200$ operations, $\beta \le 5000s + 10^4$: time $\le 2^{24s}$.
Candidates: $A_0, B_0$ (degree $\le d_y$), $A_0', B_0'$ (degree $\le d_x$), coefficients in $[-X, X]$: $(2X+1)^{2(d_x+d_y+2)} \le
2^{(4\delta+4)(1.4427\Pih + 1.585)} \le 2^{11.6\sqrt s \Pih}$ ($d_x + d_y \le 2\delta$).
Per candidate: the degree conditions ($\le 4\delta+4$ comparisons); $\gcd(A_0, B_0) = 1$ iff the resultant of the binary forms
$A, B$ of degree $d_y$ (homogenised) is nonzero, given $\max(\deg A_0, \deg B_0) = d_y$; two Leibniz resultants of order
$\le 2\delta$: $\le 2\cdot2^{4s}\cdot20s$ operations (F3). Test of $f_i(P, Q) = 0$: $F := \sum_{(j,k)} a_{jk} A_0^j B_0^{d_x-j} A_0'^k B_0'^{d_y-k}$
($f_i(P,Q)\cdot B_0^{d_x}B_0'^{d_y}$) is zero; the $\le 4\delta$ powers cost $\le 8\delta(\delta^2+1)(\delta+1) \le 75s^2$ operations, and each of the
$\le (\delta+1)^2$ monomials two products of degree-$\le\delta^2$ polynomials, one product of the two, a scalar multiple and an
addition, $\le 6(\delta^2+1)^2 + 2(2\delta^2+1)$ operations: in all $\le 170s^3$ (F1). Per candidate $\le 2^{4s}\cdot40s + 180s^3 \le 2^{4s+8}s^3$.
Bits: every coefficient handled is $\le (\delta+1)^{2\delta+2}e^{H_i}e^{2\delta\Pih}$, and Leibniz partial sums $\le 2^{4s}e^{2\delta\Pih}$:
$\le 1.4427(2\delta\Pih + 3s) + (2\delta+2)\log_2(\delta+1) + 4s + 1 \le 4.11\sqrt s \Pih$ bits. Storage $\le 25s^2$ numbers (candidate $\le 4.6s$, powers
$\le 10.8s^2$, products and accumulator $\le 17.4s$, Sylvester matrix $\le 8s$, $f_i$ $\le 4s$), $\beta \le 110s^{5/2}\Pih$.
Time $\le 2^{11.6\sqrt s\Pih + 4s + 8 + 3\log_2 s}\cdot(110s^{5/2}\Pih)^4 \le \boldsymbol{2^{6.8 s \Pih}} \le 2^{6.8\cdot10^{15} s^{20}}$.

\nsection{5}{D6 bookkeeping: the forms, \texorpdfstring{$R_1$, $R_2$, $\Phi$, $n$}{R1, R2, Phi, n} and the case split, per factor}

D6 does not compute the genus $g$; for a factor reaching D6, $g = 0$ because a parametrisation was found. It computes $n$.
\begin{itemize}
\item $A, B, A', B'$ (copy, $\le 5s$ operations); $R_1, R_2$ by Leibniz: $\le 2\cdot2^{4s}\cdot20s$ operations; $\log R \le \rho :=
  2\delta \log 2\delta + 2\delta\Pih$ (Hadamard, order $2m \le 2\delta$, entries $\le X$), $\le 1.4427\rho + 4s \le 3s\Pih$ bits.
\item $\Phi$ and $n$ by search. Every irreducible factor over $\Q$ of $B$ or $B'$ has degree $\le 2$ when $n \le 2$, and a primitive divisor $N$
  of $B$ has $H(N) \le e^{m}H(B) \le e^\delta X \le E := 3^\delta X$ (Gelfond). List all primitive linear forms $(\alpha, \beta)$ and all primitive
  quadratic forms $(\alpha, \beta, \gamma)$ with non-square discriminant, coefficients in $[-E, E]$, each up to sign: only forms
  whose first nonzero coefficient is positive are listed, so $\ell$ and $-\ell$ ($N$ and $-N$) are one candidate ($\le 2(3E)^3 =
  2^{1 + 3\log_2 3 + 3(1.585\delta + 1.4427\Pih)}$ candidates); keep those dividing $B$ or $B'$ (exact division, quotient
  coefficients capped by $e^\delta H(B)$, as in \S1). Divide every kept factor out of $B$ and $B'$ completely; if a non-constant
  cofactor remains, it has an irreducible factor of degree $\ge 3$ and $n \ge 3$; otherwise $n = \#\text{linear} + 2\cdot\#\text{quadratic}$,
  each counted once up to sign (distinct primitive forms up to sign are pairwise non-associate). This also yields $\ell$ or
  $\ell_1, \ell_2$ or $N$, the exponents $e, e'$, and $c_1, c_2$ (the constant cofactors). Per candidate: gcd of $\le 3$ numbers of
  $\le 1.4428\Pih$ bits (Euclid, $\le 1.5b + 2$ division steps each, 3 operations per step), two exact divisions of forms of
  degree $\le \delta$ ($\le 16(\delta+1)$ operations), discriminant and square test: $\le 13\Pih + 19s + 18 \le 13.01\Pih$ operations.
  Post-processing $\le 100s^3$ operations.
\item Storage $\le 29s$ numbers of $\le 3s\Pih$ bits, $\beta \le 87s^2\Pih$.
\end{itemize}
Time $\le (2^{1+3\log_2 3+3(1.585\delta+1.4427\Pih)}\cdot13.01\Pih + 2^{4s+1}\cdot40s)\cdot(87s^2\Pih)^4 \le \boldsymbol{2^{4.33 \Pih}} \le 2^{4.33\cdot10^{15} s^{19}}$.

\nsection{6}{D6, \texorpdfstring{$n = 1$}{n = 1}, per factor}

$\Phi = \ell = \alpha u + \beta v$, $B = c_1\ell^e$ ($e = d_y$), $B' = c_2\ell^{e'}$ ($e' = d_x$), $|\alpha|, |\beta| \le E$, $|c_1|, |c_2| \le X = e^{\Pih}$.
\begin{itemize}
\item Extended Euclid once: $\alpha u_1 + \beta v_1 = 1$ with $|u_1|, |v_1| \le \max(|\alpha|, |\beta|)$; $(u_k, v_k) := k(u_1, v_1)$. Cost $\le 9\Pih$ ops.
\item $k$-range: $1 \le |k| \le R_1$, $\log R_1 \le \rho \le 2\delta \log 2\delta + 2\delta\Pih$.
\item $M_k = \lcm(|c_1k^e|, |c_2k^{e'}|)$ divides $c_1c_2k^{\max(e,e')}$, so $M_k \le e^{2\Pih}R_1^{\delta}$ ($e, e' \le \delta$). (The bound
  $|c_1c_2|R_1^{e+e'}$ of Part~II \S4 is for the non-split case, where $e + e' \le \delta$; here $e + e' = d_x + d_y$
  can reach $2\delta$, and the max is what gives $R_1^\delta$.) Per $k$: the two powers, gcd by Euclid on $\le 7.3s\Pih$-bit numbers,
  lcm: $\le 40s\Pih$ operations.
\item $j$-range $[0, M_k)$: $u = u_k + \beta j$, $v = v_k - \alpha j$; $B(u, v) = c_1k^e \ne 0$ needs no test; test $c_1k^e \mid A(u, v)$ and
  $c_2k^{e'} \mid A'(u, v)$: $\le 4(\delta+1) + 10 \le 30s$ operations (homogeneous Horner, two remainders, increment).
\item Sizes: $\log \max(|u|, |v|) \le \log 2 + 1.1\delta + 3\Pih + \delta\rho \le 5.01s\Pih$; $\log|A(u, v)| \le \log(\delta+1) + \Pih + \delta\cdot5.01s\Pih$, so
  $\le 10.6s^{3/2}\Pih$ bits; $\le 12s$ stored numbers, $\beta \le 128s^{5/2}\Pih$.
\item Number of $(k, j)$: $\sum_k M_k \le 2R_1\cdot e^{2\Pih}R_1^\delta$, $\log \le \log 2 + 2\Pih + (\delta+1)\rho \le (4s + 2.83\sqrt s + 2.001)\Pih \le 6.301s\Pih$,
  i.e.\ $\le 2^{9.093s\Pih}$.
\end{itemize}
Time $\le 2^{9.093s\Pih}(40s\Pih + 30s)\cdot(128s^{5/2}\Pih)^4 \le \boldsymbol{2^{9.1 s \Pih}} \le 2^{9.1\cdot10^{15} s^{20}}$.

\nsection{7}{D6, \texorpdfstring{$n = 2$}{n = 2} split, per factor}

$\Phi = \ell_1\ell_2$ (distinct primitive linear forms, coefficients $\le E$), $R := \max(R_1, R_2)$, $\log R \le \rho$ (also for $R_2$: $m' \le \delta$).
\begin{itemize}
\item Pairs $(k_1, k_2)$, $1 \le |k_1|, |k_2| \le R$: $\le 4R^2 \le 2^{2 + 2\cdot1.4427\rho} \le 2^{4.73s\Pih}$.
\item Per pair: Cramer with $D_0 := \det(\ell_1, \ell_2) \ne 0$, integrality of $u, v$ (two exact divisions), $B(u, v) = c_1k_1^{e_1}k_2^{e_2} \ne 0$
  needs no test, evaluate $A, A'$ and the two remainders: $\le 12(\delta+1) + 15 \le 20s$ operations.
\item Sizes: $\log \max(|u|, |v|) \le \log 2 + \rho + 1.1\delta + \Pih$; $\log|A(u, v)| \le 5.2s\Pih$, $\le 7.5s\Pih$ bits; $\beta \le 90s^2\Pih$.
\end{itemize}
Time $\le 2^{4.73s\Pih}\cdot20s\cdot(90s^2\Pih)^4 \le \boldsymbol{2^{4.8 s \Pih}} \le 2^{4.8\cdot10^{15} s^{20}}$.

\nsection{8}{D6, \texorpdfstring{$n = 2$}{n = 2} non-split, per factor (quoted)}

From Part~II \S4 with $\Pih$ in place of $\Pi$ (its derivation uses only coefficients $\le e^{\Pi}$ and
$\Pi \le 10^{15} s^{19}$, both true of $\Pih$): $\le 2R_1M_k^2$ calls of Dec, each $\le 2^{20\ell+60}$ with $\ell \le 11s\Pih$: $\boldsymbol{2^{250 s \Pih}}$
$\le 2^{2.5\cdot10^{17} s^{20}}$. The admissibility test of each class $(u_0, v_0)$ (two evaluations and remainders, $\le 30s$
operations on $\le 10.6s^{3/2}\Pih$-bit numbers as in \S6) is not itemised there; it costs $\le 2^{29s\Pih}\cdot2^{5+4\log_2(128s^{5/2}\Pih)}$
in all, inside the $2^{s\Pih-60}$ slack between $2^{29s\Pih}\cdot2^{220s\Pih+60}$ and $2^{250s\Pih}$.
Outer storage. During a call of Dec the tapes also hold D6's data ($\le 129s^{5/2}\Pih =: \beta_o$ bits, as in \S6, with D1's
data). Theorem~B's $2^{20\ell+60}$ uses Dec's own accounting; under \S0.1 taken literally (every operation costs
(total storage)$^4$), Dec's storage is $\le 2^{3\ell+13}$ bits (its cycle list of $\le 20h^2$ entries of $\le 7\cdot22\ell$ bits plus working
integers), so each of its $\le 2^{9\ell+16}$ operations costs $\le (2^{3\ell+13} + \beta_o)^4 \le (2^{3\ell+14}\beta_o)^4$ and a call costs
$\le 2^{21\ell+72}\beta_o^4 \le 2^{231s\Pih+72}\beta_o^4$. With $\le 2^{29s\Pih}$ calls and the admissibility tests, the non-split case costs
$\le 2^{260s\Pih + 73 + 4\log_2 \beta_o} \le \boldsymbol{2^{261 s \Pih}} \le 2^{2.61\cdot10^{17} s^{20}}$. This is the figure used in \S9.

\nsection{9}{Sum}

At most $d \le 0.8165s$ factors; per factor D2, D3, D5 (one of the two cases), D6 bookkeeping and one of \S6--\S8 run
(D5's $\delta \ge 2$ branch and D6 only when $\delta \ge 2$). With $\Pih \le 10^{15} s^{19}$, every step's exponent is at most $2.61\cdot10^{17} s^{20}$, so
\begin{multline*}
T(\text{all steps but D4}) \le 2^{21s} + 2^{12s^2} + 0.8165s\cdot(2^{22s} + 2^{51s^2} + 2^{20s} + 2^{24s} + 2^{6.8s\Pih} + 2^{4.33\Pih}
+ 2^{261s\Pih})\\ \le 2^{2.61\cdot10^{17} s^{20} + \log_2(2 + 5.8s)} \le 2^{2.7\cdot10^{17} s^{20}}.
\end{multline*}

\textbf{Final line.} The sum of all steps other than D4 is at most $2^{P(s)}$ with $P(s) = 10^{18} s^{20}$ for every input of
size $s \ge 3$; and $P(s) + 1 \le s^{2^{420}}$ for all $s \ge 3$, because $\log_2(10^{18} s^{20} + 1) \le 60 + 20 \log_2 s \le 2^{420} \log_2 s$
(the left side is $\le 60 + 20x$ and the right side $2^{420}x$ with $x = \log_2 s$; their difference is increasing in $x$ and
positive at $x = \log_2 3$, as $(2^{420} - 20) \log_2 3 \ge 60$). With \S3a (D4 summed $\le 2^{s^{2^{420}}/2}$):
\[
T(f) \le 2^{s^{2^{420}}/2} + 2^{P(s)} \le 2^{s^{2^{420}}} + 2^{s^{2^{420}}} = 2^{s^{2^{420}}+1} \le 2^{s^{2^{420}+1}}
\]
($s^{2^{420}}(s - 1) \ge 1$).

\nsection{10}{Against Part I}

\begin{itemize}
\item D1, D2, Lemma~2.3, D5: the search bounds $e^{2d}e^s$, $e^{H_i}$, $e^{p_1(s)}$, $e^{\Pi(s)}$ are not
  integers and $\Pi$ involves logarithms of non-integers ($s$, $H_i$); \S0.3 gives integer bounds that dominate them and
  keep $\Pih \le 10^{15} s^{19}$. ($\Pih$ is the logarithm of the integer $X$, not itself an integer.)
\item Lemma~2.3 (``computable in time $2^{O(s^2)}$''): the list of $a$'s and the roots $b$ found by the
  Cauchy range cost $2^{51s^2}$ (\S3).
\item Lemma~2.8, ``$\Pi(s) \le 10^{15} s^{19}$'': holds, with $\Pi \le 1.19\cdot10^{14} s^{19}$ (F5).
\item The non-split case: Part~II \S4 states it as $\le 2^{250s\Pi}$. With $\Pih$ (the box actually searched) in
  place of $\Pi$ it is $\le 2^{250s\Pih}$, and under \S0.1 taken literally $\le 2^{261s\Pih}$ (\S8), the figure of
  Part~I \S4. Immaterial for $P$.
\item Part~I \S4 does not itemise D5 with $\delta = 1$ ($2^{20s}$) and the D5 set-up ($2^{24s}$); they are in \S9 here.
\end{itemize}

\nsection{11}{Evidence and check}

The operation counts and sizes are a written count. The script checks F1--F6, the step exponents of \S1--\S7 and the main count
and bit bounds (not every intermediate operation-count constant; those are covered only by the reading of the written count) and the sum of
\S9; these are evaluated by \code{checks/running-time-explicit-check.py} on a geometric grid of real $s$ in $[3, 10^8]$ (ratio $1.0005$)
and on the integers $3..1999$, $\Pih$-dependent ones at $\Pih = 10^{19} s$ and the sum at $\Pih = 10^{15} s^{19}$, in floating point
(numerical corroboration of the elementary proofs given above). Run: \texttt{python3} \code{checks/running-time-explicit-check.py}
prints \texttt{PASS} for every line and \texttt{ALL OK}. Controls that must fail, and do: $P(3) + 1 \le 3^{20}$; $\Pi_{\max}(3) \le 10^{12}\cdot3^{19}$
($\Pi_{\max}(3) = 1.29\cdot10^{23}$); D1's exponent $\le 4s^2$ at $s = 3$; the $n = 1$ count exponent $\le 6s\Pih$ at $s = 3$; and, in exact
arithmetic, the D4 inequality with $2^{420} \log_2 s - 1$ replaced by $2^{419} \log_2 s$. The final line and the D4 inequality
are not testable in floating point ($2^{420}$ swamps the other terms); the script checks both at $s = 3$ in exact
integer/rational arithmetic ($\log_2 3$ bracketed by $2^{15849} < 3^{10000} < 2^{15850}$), and for $s > 3$ they follow from the
monotonicity stated with their proofs (\S3a, \S9).

\end{document}